\ifdefined\pdfminorversion\pdfminorversion=4\relax\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=0\relax\fi
\documentclass[11pt,letterpaper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{aliascnt}
\usepackage[shortlabels]{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=magenta,linkcolor=blue,citecolor=magenta]{hyperref}
\usepackage[capitalise]{cleveref}
\crefformat{equation}{(#2#1#3)}
\hypersetup{pdftitle={On the high-momentum hypothesis of Nachtergaele and Yau},
  pdfauthor={Matthew Rosenzweig},
  pdfsubject={Finite-range interactions and the quantum Euler limit}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newaliascnt{cor}{thm}
\newtheorem{cor}[cor]{Corollary}
\aliascntresetthe{cor}
\newaliascnt{prop}{thm}
\newtheorem{prop}[prop]{Proposition}
\aliascntresetthe{prop}
\newaliascnt{lemma}{thm}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\theoremstyle{definition}
\newaliascnt{remark}{thm}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{ex}{thm}
\newtheorem{ex}[ex]{Example}
\aliascntresetthe{ex}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{remark}{Remark}{Remarks}
\crefname{thm}{Theorem}{Theorems}
\crefname{cor}{Corollary}{Corollaries}
\crefname{prop}{Proposition}{Propositions}
\crefname{ex}{Example}{Examples}
\numberwithin{equation}{section}
\setlist{listparindent=\parindent,parsep=0pt}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\renewcommand{\d}{\mathsf{d}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Num}{\mathcal{N}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Hil}{\mathcal{H}}
\newcommand{\tails}{\mathcal{R}}
\newcommand{\vep}{\varepsilon}
\newcommand{\p}{\partial}
\newcommand{\ol}{\overline}
\newcommand{\id}{\mathbf{1}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\ii}{i}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\DeclarePairedDelimiter{\pa}{(}{)}
\DeclarePairedDelimiter{\br}{[}{]}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\esssup}{ess\,sup}
\newcommand{\av}[1]{\langle #1\rangle}

\title[The high-momentum hypothesis of Nachtergaele and Yau]
{On the high-momentum hypothesis of Nachtergaele and Yau}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\address{Matthew Rosenzweig, Department of Mathematical Sciences, Carnegie Mellon University, 7127 Wean Hall, 5000 Forbes Avenue, Pittsburgh, PA 15213, USA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{https://matthewrosenzweigwork-max.github.io/}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's ChatGPT wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349, and by OpenAI through their academic researcher initiative.}

\begin{document}
\begin{abstract}
In their derivation of the compressible Euler equations from the
Schr\"odinger evolution of a gas of spinless fermions, Nachtergaele
and Yau assume a Gaussian bound on the one-particle momentum
distribution. We show that this bound is incompatible with their
assumptions on the interaction and the initial datum. In fact, on
any sufficiently large torus, the momentum distribution has no
exponential moment except possibly at countably many times. To prove this, it
suffices to consider the contribution of the two-particle sector.
Since the probability of having
exactly two particles may tend to zero as the volume tends to
infinity, one may ask whether the bound holds if one takes the
thermodynamic limit before removing the momentum cutoff. We answer
this question for grand-canonical local Gibbs initial data with
fixed continuous macroscopic multipliers and positive inverse
temperature. In this order of limits, we prove the Gaussian bound
for the free gas, whereas for the interactions of Nachtergaele and
Yau the bound fails already at time zero. The derivation of the
Euler equations for the interacting gas remains open.
\end{abstract}
\maketitle
\markboth{THE HIGH-MOMENTUM HYPOTHESIS OF NACHTERGAELE AND YAU}
         {THE HIGH-MOMENTUM HYPOTHESIS OF NACHTERGAELE AND YAU}

\section{Introduction}\label{s:intro}

We consider the compressible Euler equations
\begin{equation}\label{e:euler}
 \begin{cases}
 \p_T\rho+\Div(\rho u)=0,\\
 \p_T(\rho u)+\Div(\rho u\otimes u)+\nabla P=0,\\
 \p_T e+\Div((e+P)u)=0,
 \end{cases}
 \qquad (T,X)\in[0,T_0]\times\T^3,
\end{equation}
where $\rho,u,e$ denote the mass density, velocity, and energy per
unit volume, respectively, and $P$ denotes the pressure.
Nachtergaele and Yau \cite{NY} studied the derivation of
\eqref{e:euler} from the Schr\"odinger evolution of a gas of
fermions with finite-range interactions, the pressure law being
determined by the thermodynamics of the gas. We take the particle
mass and $\hbar$ equal to one.

Given a smooth solution of \eqref{e:euler} whose values remain in a
one-phase region, we associate to $(\rho,\rho u,e)$ a family of
local Gibbs states on the torus of side length $\vep^{-1}$. The
microscopic and macroscopic space-time variables are related by
\begin{equation}
 (X,T)=(\vep x,\vep t).
\end{equation}
We denote by $\omega_t^\vep$ the local Gibbs state corresponding to
the solution of \eqref{e:euler} at time $\vep t$ and by $\Gamma^\vep(t)$
the solution of the von Neumann equation with initial datum
$\omega_0^\vep$. Under assumptions on the interaction and the
ergodic stationary states of the dynamics, together with bounds on
high momenta and local particle numbers, Nachtergaele and Yau
\cite[Theorem~2.1]{NY} proved that
\begin{equation}\label{e:relent}
 \lim_{\vep\to0}\sup_{0\leq t\leq T_0/\vep}
 \vep^3 S(\Gamma^\vep(t)\mid\omega_t^\vep)=0,
 \qquad S(\gamma\mid\omega)\coloneqq\Tr(\gamma(\log\gamma-\log\omega)).
\end{equation}
Here, $S(\gamma\mid\omega)=+\infty$ if $\ker\omega\not\subseteq\ker\gamma$.
In particular, \eqref{e:relent} implies convergence of the local
conserved quantities tested against smooth macroscopic functions.

Differentiating the relative entropy, we encounter the microscopic
currents of the conserved quantities, which are unbounded operators.
To estimate them, Nachtergaele and Yau introduce a momentum cutoff
and control the error by assuming a Gaussian bound on the
one-particle momentum distribution.

At positive temperature, one might expect such a bound in view of
the factor $e^{-\beta H}$ in the Gibbs state. Observe, however,
that this factor suppresses large values of the \emph{energy}.
In fact, for the interactions considered in \cite{NY} and a
sufficiently large torus, we will see that the momentum distribution
of every two-particle eigenfunction of $H$ fails to have even an
exponential moment.

We show that the high-momentum assumption in \cite{NY} fails for
the solution with the prescribed local Gibbs initial datum. At
fixed volume, it suffices for our argument that the probability of
having exactly two particles be positive. Since this probability may
tend to zero as the volume tends to infinity, one may ask whether
the desired bound holds if one first takes the thermodynamic limit
at fixed momentum cutoff. Our second main result rules out a bound
uniform in the cutoff even in this order of limits.

\subsection{The many-body problem and the high-momentum assumption}
We work in arbitrary dimension $\d\geq1$. Let
\begin{equation}
 \Lambda_L\coloneqq\R^\d/(L\Z)^\d,\qquad
 \Lambda_L^*\coloneqq\frac{2\pi}L\Z^\d,\qquad
 e_p(x)\coloneqq L^{-\d/2}e^{\ii p\cdot x},\quad p\in\Lambda_L^* .
\end{equation}
We consider spinless fermions with pair interaction $W$. Unless
otherwise specified, we assume
\begin{equation}\label{e:W}
 W\in C_c(\R^\d;\R),\qquad W(-x)=W(x),\qquad W\not\equiv0,\qquad
 \supp W\subset\ol{B_R(0)},\qquad L>2R .
\end{equation}
We denote by $W_L$ the periodization of $W$, which agrees with $W$
on the centered fundamental cube. On the fermionic Fock space
$\F_L=\bigoplus_{n\geq0}\bigwedge^n L^2(\Lambda_L)$, the Hamiltonian
$H=\bigoplus_{n\geq0} H_n$ is given by
\begin{equation}\label{e:H}
 H_n=T_n+V_n,\qquad T_n=-\frac12\sum_{j=1}^n\Delta_j,\qquad
 V_n(X)=\sum_{1\leq i<j\leq n}W_L(x_i-x_j),
\end{equation}
where $X=(x_1,\ldots,x_n)$ and $H_0=0$. At fixed $n$, $V_n$ is
bounded, so that $H_n$ is self-adjoint on the antisymmetric $H^2$
space. Given a density matrix $\Gamma(0)$ on $\F_L$, we denote its
evolution by $\Gamma(t)=e^{-\ii tH}\Gamma(0)e^{\ii tH}$.

Let $a_p=a(e_p)$ denote the annihilation operator for the plane wave
$e_p$, $n_p=a_p^*a_p$ the occupation number operator, and
$\Num=\sum_p n_p$ the number operator. We take the scalar product
linear in its second argument. We write
\begin{equation}\label{e:def}
 N_p(\Gamma)\coloneqq\Tr(\Gamma n_p),\qquad
 \M_a(\Gamma)\coloneqq\frac1{L^\d}\sum_{p\in\Lambda_L^*}e^{a|p|}N_p(\Gamma),
 \qquad a>0,
\end{equation}
where a nonnegative sum is understood as the supremum of its finite
partial sums. We occasionally write $\Gamma_L$ to emphasize the
dependence on $L$.

Throughout the article, we cite the accepted version of \cite{NY},
\href{https://arxiv.org/abs/math-ph/0209027v2}{\texttt{math-ph/0209027v2}}.
In dimension $\d=3$, with $L=\vep^{-1}$, assumption II.1 of
\cite[Section~2.3, pp.~14--16]{NY} reads, in our normalization,
\begin{equation}\label{e:NY}
 \sup_{0\leq t\leq T_0 L}\frac1{L^3}
    \sum_{p\in\Lambda_L^*}e^{c|p|^2}N_p(\Gamma_L(t))\leq C_{T_0}
 \qquad\text{for some }c>0 .
\end{equation}
In view of the discussion of the free gas in \cite{NY}, we interpret
the momentum integral in \cite[(2.19)]{NY} as a sum over the Fourier
modes of the periodic box of \cite[Section~2.1, p.~10]{NY}.
At fixed $L$, changing the normalization of the Fourier transform
only multiplies the sum by a finite positive constant and therefore
does not affect its finiteness. We discuss the interpretation as an
integral over $\R^3$ in \cref{r:literal} below. Observe that for
every $a,c>0$,
\begin{equation}\label{e:compare}
 e^{a|p|}\leq e^{a^2/(4c)}e^{c|p|^2}.
\end{equation}

Assumption~I of \cite{NY} requires that $W$ be radial, of class $C^1$,
and supported in a ball of radius $R$, and that it admit the
decomposition $W=W_0+W_1$ of \cite[(2.18)]{NY}, where $W_0\geq0$,
$W_0(0)>0$, and $W_1$ is positive definite. In particular,
$W(0)\geq W_0(0)>0$, so that \eqref{e:W} holds for $L>2R$.

Assumption~I therefore excludes the free gas. The same high-momentum assumption
appears in \cite[Section~4, p.~473]{ICM}, where the stability
inequality alone would allow $W=0$.

\subsection{Main results at fixed volume}
Suppose that the probability of having at least two particles is
positive. We first show that the integral of any exponential moment
over a time interval of positive length is infinite. For local Gibbs states,
we prove divergence at the initial time itself. In the definition
of these states (see \cref{s:local}), we allow for bounded measurable
multipliers, with the inverse temperature bounded away from zero.

\begin{thm}\label{t:main}
Suppose that \eqref{e:W} holds.
\begin{enumerate}[(i)]
 \item Suppose that $\Tr(\Gamma(0)\id_{\{\Num\geq2\}})>0$. Then for
 every $a>0$ and every bounded interval $I$ of positive length,
 \begin{equation}\label{e:time}
  \int_I\M_a(\Gamma(t))\dd t=+\infty .
 \end{equation}
 In particular, $\M_a(\Gamma)=+\infty$ for every stationary state
 satisfying the same particle-number assumption.
 \item If $\Gamma(0)$ is a grand-canonical local Gibbs state or a
 canonical local Gibbs state with $n\geq2$, as in \eqref{e:G}, then
 $\M_a(\Gamma(0))=+\infty$ for every $a>0$.
\end{enumerate}
\end{thm}

\begin{cor}\label{c:NY}
In the periodic continuum setting of \cite[Theorem~2.1]{NY}, let
$T_0>0$ and suppose that \cite[(2.16)]{NY} defines a Gibbs state
with a self-adjoint, number-preserving exponent and a finite partition
function. Then this choice of initial datum and assumption~I
preclude assumption~II.1 for every $\vep>0$ such that $\vep^{-1}>2R$,
even if $c=c(\vep)>0$ and $C_{T_0}=C_{T_0}(\vep)<\infty$ in
\eqref{e:NY}.
\end{cor}

\begin{proof}
Since the exponential in \cite[(2.16)]{NY} preserves particle number,
it follows from the spectral theorem that its restriction to the
two-particle sector has strictly positive trace. As the partition
function is finite and includes the contribution of the vacuum, the
probability of having exactly two particles is positive. If
\eqref{e:NY} held, then by \eqref{e:compare}, we would have
\begin{equation}
 \int_0^{T_0L}\M_a(\Gamma_L(t))\dd t
 \leq T_0L e^{a^2/(4c)}C_{T_0}<\infty,
\end{equation}
which contradicts \cref{t:main}(i). Under the assumptions of
\cref{s:forms}, we already obtain a contradiction at $t=0$ by part~(ii).
\end{proof}

Thus, for every $0<\vep<1/(2R)$, the assumptions on the interaction
and the initial datum are incompatible with the high-momentum
assumption, independently of the non-implosion and ergodicity
assumptions. In this sense, \cite[Theorem~2.1]{NY} is vacuous in
the stated interacting continuum setting. We emphasize that this
observation neither refutes the conditional implication in that
theorem nor furnishes a counterexample to convergence to the Euler equations.

Can the momentum tail decay exponentially along a sequence of
cutoffs even though every exponential moment diverges? To see the
relevance of this question to \cite[Theorem~2.1]{NY}, recall from
\cite[Section~7.2, p.~43]{NY} that, after taking the other limits,
the factor multiplying the cutoff error in the Gr\"onwall estimate is
\begin{equation}\label{e:loss}
 \delta^{-1}T_0 M\exp(\delta^{-1}T_0 M),
\end{equation}
where $M$ is the momentum cutoff and $\delta>0$ is fixed sufficiently
small in the large deviation estimate. For fixed $T_0$, it suffices
that the product of \eqref{e:loss} and the error tend to zero along
\emph{one} sequence of cutoffs. As we illustrate in \cref{r:sparse},
a measure with no exponential moment can have a tail this small
along a subsequence. Our next result rules out such a subsequence
for the momentum tail outside a set of times of Hausdorff dimension
zero. On the other hand, the error in the current is signed, so that
cancellations may occur (see \cref{s:current}).

\begin{samepage}
We write
\begin{equation}
 \M_a(t)=\M_a(\Gamma(t)),\qquad
 \tails_t(M)\coloneqq\frac1{L^\d}\sum_{|p|>M}N_p(\Gamma(t)).
\end{equation}

\Needspace*{3\baselineskip}
\begin{thm}\label{th:time}
Suppose that \eqref{e:W} holds and
$\Tr(\Gamma(0)\id_{\{\Num\geq2\}})>0$.
\begin{enumerate}[(i)]
 \item For every $a,K>0$, the set $\{t\in\R:\M_a(t)\leq K\}$
 is locally finite. In particular, the set of times at which
 $\M_a(t)<\infty$ for some $a>0$ is at most countable.
 \item There exists a set $E\subset\R$ of Hausdorff dimension zero
 such that for every $t\notin E$ and every $b>0$,
 \begin{equation}\label{eq:raw}
  \lim_{M\to\infty} e^{bM}\tails_t(M)=+\infty .
 \end{equation}
 The same limit holds with $\tails_t(M)$ replaced by
 $\int_A\tails_t(M)\dd t$ for any fixed measurable $A\subset\R$
 of positive measure.
\end{enumerate}
\end{thm}
\end{samepage}

For a stationary state satisfying the same particle-number assumption,
$\tails_t$ is independent of $t$, so that \eqref{eq:raw} holds at
every time.

\begin{remark}\label{r:sparse}
The set of times at which \eqref{eq:raw} fails may be uncountable,
as we show at the end of \cref{s:times}. To see why the divergence
of the exponential moments alone does not suffice for \eqref{eq:raw},
let $r_1=2$, $r_{j+1}=r_j^3$, and
$\mu=\sum_{j\geq1}e^{-r_j^2}\delta_{r_{j+1}}$. Then, for every $a>0$,
\begin{equation}
 \int e^{ar}\dd\mu(r)=\sum_{j\geq1}e^{ar_j^3-r_j^2}=+\infty,
 \qquad
 \mu((r_j,\infty))=\sum_{k\geq j}e^{-r_k^2}\leq2e^{-r_j^2}.
\end{equation}
Thus, even after multiplication by \eqref{e:loss} with $M=r_j$, the
tail in this example tends to zero.
\end{remark}

\begin{remark}\label{r:literal}
Suppose that we interpret \cite[(2.19)]{NY} literally, integrating
over $\R^3$ the squared modulus of the Fourier transform on the box.
With this interpretation, the assumption excludes even a free gas
with positive probability of having at least one particle.
Indeed, let $\gamma$ denote the one-particle density matrix,
i.e.\ $\la g,\gamma f\ra=\Tr(\Gamma a(f)^*a(g))$, and let
$u_p(x)=e^{\ii p\cdot x}$ on the box. By the canonical anticommutation
relations, $0\leq\gamma\leq1$. Given an orthonormal basis $(f_j)_j$
of the one-particle space, we extend each $\sqrt\gamma f_j$ by zero
outside the box. By Tonelli's and Plancherel's theorems, we find
\begin{align}
 \frac1{(2\pi)^3}\int_{\R^3}\la u_p,\gamma u_p\ra\dd p
 &=\frac1{(2\pi)^3}\sum_j\int_{\R^3}
       |\la\sqrt\gamma f_j,u_p\ra|^2\dd p\notag\\
 &=\sum_j\|\sqrt\gamma f_j\|_2^2=\Tr\gamma=\Tr(\Gamma\Num).
\end{align}
Thus, finiteness of the weighted integral implies that the expected
particle number is finite. Denoting the strictly positive eigenvalues
of $\gamma$ by $\kappa_j$ and extending the corresponding normalized
eigenfunctions $\varphi_j$ by zero outside the box, we have
$\la u_p,\gamma u_p\ra=\sum_j\kappa_j|\widehat\varphi_j(p)|^2$,
where $\widehat\varphi_j(p)=\int e^{-\ii p\cdot x}\varphi_j(x)\dd x$.
For $a>0$ and $0<b<a/2$, by the Cauchy--Schwarz inequality,
\begin{equation}
 \int_{\R^3}e^{b|p|}|\widehat\varphi_j(p)|\dd p
 \leq\pa*{\int_{\R^3}e^{-(a-2b)|p|}\dd p}^{1/2}
      \pa*{\int_{\R^3} e^{a|p|}|\widehat\varphi_j(p)|^2\dd p}^{1/2}.
\end{equation}
If the Gaussian integral were finite, then by \eqref{e:compare},
the right-hand side would be finite for every $j$. It would follow
by Fourier inversion that $\varphi_j$ admits a real analytic
representative. Since $\varphi_j$ is compactly supported, it would
vanish identically, a contradiction.
\end{remark}

\subsection{The thermodynamic limit}
If \eqref{e:NY} holds uniformly in $L$, then it also holds with
the sum restricted to $|p|\leq K$. In arbitrary dimension, the
corresponding weaker bound reads
\begin{equation}\label{e:introweak}
 \limsup_{L\to\infty}\sup_{0\leq t\leq T_0L}
 \frac1{L^\d}\sum_{|p|\leq K}e^{c|p|^2}N_p(\Gamma_L(t))\leq C
\end{equation}
for every fixed $K>0$, with $c>0$ and $C<\infty$ independent of $K$.
The converse fails even for the free gas with smooth multipliers
(see \cref{ex:bump}).

Consider the grand-canonical local Gibbs state with multipliers
$(\zeta_0,\xi_0,\beta_0)(x/L)$ corresponding to particle number,
momentum, and energy, respectively. We assume that the profiles are
fixed bounded measurable functions on $\T^\d$ and that $\beta_0\geq\beta_*>0$.
For the interactions of \cite{NY} and continuous profiles, we show
that already at the initial time,
\begin{equation}
 \lim_{K\to\infty}\liminf_{L\to\infty}\frac1{L^\d}
       \sum_{|p|\leq K}e^{a|p|}N_p(\Gamma_L(0))=+\infty
        \qquad\forall a>0 .
\end{equation}
In particular, by \eqref{e:compare}, \eqref{e:introweak} fails.
We refer to \cref{weak,c:iterated} for the more general hypotheses
on the interaction and the multipliers. For the grand-canonical free
gas, we prove \eqref{e:introweak} for every $0<c<\beta_*/2$, even
for bounded measurable profiles (see \cref{p:free}).

As the probability of any fixed particle-number sector may tend to
zero with increasing volume, we work directly with the measures
$L^{-\d}\sum_p N_p(\Gamma_L(t))\delta_p$. In \cref{t:large}, we
average these measures over time intervals whose lengths are bounded
away from zero for all sufficiently large $L$. Assuming that the
averaged measures are tight and that their masses are bounded above
and away from zero, we show that every weak limit $\nu$ satisfies
\begin{equation}
 \lim_{M\to\infty}e^{bM}\nu(\{|p|>M\})=+\infty\qquad\forall b>0 .
\end{equation}
Moreover, for every sequence $M_L\to\infty$, the exponential moments
of the averaged measures truncated to $|p|\leq M_L$ diverge.
For stationary states, we may omit the time average. In particular,
the result applies to both homogeneous equilibrium ensembles at
positive temperature under the usual stability assumption
(see \cref{c:gibbs}).

\subsection{Relation to previous work}\label{s:literature}
In \cite[Section~4]{ICM}, Nachtergaele and Yau describe the cutoff
assumptions as conjectures. They also impose these assumptions on
Gibbs states in the one-phase region and suggest the use of a
high-temperature cluster expansion \cite[p.~15]{NY}. The result of
Gallavotti, Lebowitz, and Mastropietro \cite{GLM} cited there concerns
large deviations of the number of particles in a spatial region of
a dilute quantum gas and does not yield a bound on the high-momentum
tail.
In fact, for a homogeneous grand-canonical Gibbs state at any positive
temperature, the two-particle sector alone precludes \eqref{e:NY}
(see \cref{s:finite}).

The role of the ergodicity assumption in \cite{NY} has been noted
by Plech\'a\v{c}, Sandberg, and Szepessy \cite[p.~3 of the preprint]{PSS}
and by Hannani \cite[p.~2 of the preprint]{Ha}, who singles out
assumption~III as difficult to verify for physical systems.
Concerning the construction of local equilibrium states, Duboscq
and Pinaud \cite{DP} prove existence and uniqueness of the minimizer
of the many-body quantum entropy under local constraints.
As discussed following \cite[Theorem~3.1]{DP}, identifying the
minimizer with a local Gibbs state of the form \eqref{e:G} is a
separate question. Here, we consider the state
prescribed in \cite[(2.16)]{NY}.

In comparing our results with the physics literature on the relation
between high momenta and short-distance correlations, we emphasize
that we keep the potential \emph{fixed} as $|p|\to\infty$.
In a perturbative computation,
Galitskii and Yakimets \cite[pp.~637--638, Eqs.~(7)--(12)]{GY}
predicted a non-Maxwellian contribution to the equilibrium momentum
distribution. For short-range forces, the $|p|^{-4}$ law they obtain
concerns the regime $p_F\ll |p|\ll1/a$, where $p_F$ is a
characteristic momentum and $a$ the interaction range. See also
Starostin et al.\ \cite{Star} for dense plasmas. Similarly, for a
two-component Fermi gas with large scattering length, the
$|p|^{-4}$ law discussed by Tan \cite[Section~I]{Tan} requires
$|p|\ll r_0^{-1}$ when the effective interaction radius $r_0$ is
positive. Neither regime describes the limit $|p|\to\infty$ at
fixed positive range.

For Coulomb systems, the coefficient of the $|p|^{-8}$ contribution
to the electron momentum distribution in three dimensions is
determined by correlations at coincidence (see Kimball
\cite{K73,K75} and Hofmann, Barth, and Zwerger \cite{HBZ}).
Concerning the analyticity of Coulombic one-particle density matrices
away from the nuclei and the diagonal, as well as estimates for
their derivatives near the diagonal, see Hearnshaw and Sobolev
\cite{HS,HSD}. Amado and Woloshyn \cite{AW} and Amado \cite{Am}
studied the behavior of the one-particle distribution at large
momenta for finite nuclei. For $\widehat V(k)\sim |k|^{-\ell}$,
$\ell>1$, Frankfurt, Sargsian, and Strikman
\cite[Sections~2.1.1--2.1.2, (7)--(8)]{FSS} discuss the ground-state
asymptotics $n(k)\sim |k|^{-4}|\widehat V(k)|^2$. A smooth compactly
supported potential need not have a power-law asymptotic of this form.
In fact, for such potentials, all polynomial moments of the momentum
distribution of the homogeneous canonical Gibbs state at fixed
volume are finite (see \cref{r:poly}).

A similar obstruction to the finiteness of exponential moments arises
in finite-range scattering. For two-component fermions with $k_{\rm typ}b\ll1$,
where $k_{\rm typ}$ is a typical wave number and $b$ is the range,
Werner and Castin \cite[Section~VI.D, (82)--(83)]{WC} relate the
momentum distribution at large wave number to the squared modulus
of the Fourier transform of the zero-energy scattering solution.
For a three-dimensional homogeneous Bose gas, under the assumption
that the free energy depends on the potential only through the
scattering length, Cherny \cite[(5), (21)]{Ch} obtains a formula of
the form
\begin{equation}\label{e:scatt}
 n(p)=A|p|^{-4}|\widehat{W\varphi}(p)|^2,
\end{equation}
where $\varphi$ is the zero-energy scattering solution and $A$ is
independent of $p$.

Indeed, suppose that \eqref{e:scatt} holds for all $|p|>P$ with
$A>0$ and $0\neq f=W\varphi\in L^2(\R^3)$ compactly supported.
Since $r^4e^{-ar/2}$ is bounded on $\R_+$ for $a>0$, we have
\begin{equation}
 \int_{|p|>P} e^{a|p|/2}|\widehat f(p)|^2\dd p
 \leq\frac{C_a}{A}\int_{|p|>P}e^{a|p|}n(p)\dd p .
\end{equation}
If the right-hand side were finite, then applying Plancherel's
theorem on the remaining ball and arguing as in \cref{r:literal},
we would obtain $e^{b|p|}\widehat f\in L^1$ for $0<b<a/4$.
Thus, $f$ would be real analytic. Since $f$ is compactly supported,
we would deduce that $f$ vanishes identically, a contradiction.

These scattering results differ from the setting of \cite{NY} in
the statistics of the particles or the number of spin components.
In the single-component
fermionic model, antisymmetry makes the two-particle wave function
odd in the relative coordinate, so its $s$-wave component vanishes.
For spinless fermions near a $p$-wave resonance, Yoshida and Ueda
\cite[(14), pp.~3--4 of the preprint]{YU} obtain a $|p|^{-2}$ law
for momenta large on the many-body scale but small compared with
the inverse microscopic length.
We use the many-body Schr\"odinger equation directly, without a
diluteness assumption or a scattering formula. To the best of our
knowledge, neither the incompatibility in \cref{c:NY} nor the tail
estimate of \cref{t:large} for stationary states and time averages
has previously been established.

\subsection{Idea of the proof and organization of the article}
Suppose that the momentum distribution of a two-particle eigenfunction
$\psi$ has an exponential moment. Then $\psi$ is jointly real analytic
in the two positions. By the Schr\"odinger equation, so is
$W_L(x_1-x_2)\psi$. Since the latter vanishes on a nonempty open
set, it vanishes identically. It follows that $\psi$ vanishes on
the open set where $W_L(x_1-x_2)\neq0$, hence everywhere.

For more than two particles, there need not be a configuration at
which all the interactions vanish. In \cref{s:finite}, we vary two
positions $x,y$ independently, keeping the others fixed. Taking a
difference in $x$ and then in $y$ eliminates every interaction except
that between $x$ and $y$. To take this mixed difference in the
Schr\"odinger equation, one would like to divide by the wave function.
We avoid the division by multiplying the equation at each of the four
configurations by the product of the values of the wave function at
the other three.
In \cref{s:local}, we use the equations for a finite family of
eigenfunctions to reduce the case of variable multipliers to the
preceding argument. The difficulty here is that the coefficients
of the one-body terms may only be distributions.

In \cref{s:times}, we use smallness of the tail at two nearby times
to approximate the potential term by a difference quotient. We
estimate the error in $H^{-2}$. The estimate may hold only along
a sparse sequence of cutoffs. By truncating each of the other
three factors in Fourier space, we can estimate the error in the
mixed difference without differentiating $W$. A uniqueness argument
for functions admitting approximations with exponentially small
error then takes the place of analytic continuation.

In the thermodynamic limit, we use the two-particle \emph{density
matrix} in place of the two-particle sector. Its equation involves
both $W(x_1-x_2)$ and the interaction $W(x_1-z)$ with a third
particle. Since we integrate in $z$, we may translate $z$ along
with $x_1$, leaving $W(x_1-z)$ unchanged. We cannot do the same for
$W(x_1-x_2)$, as we need to translate $x_1,x_2$ independently.
We therefore solve the equation for the term involving the interaction
between the first two particles and approximate the remaining terms.
In \cref{s:large}, we show in this way that exponential decay of the
tail along a subsequence would force the two-particle density matrix
to vanish, in contradiction with the strict positivity of the
particle density. We apply the argument to Gibbs states in
\cref{s:end}, freezing the multipliers to obtain the equation at
time zero. In \cref{s:scope}, we examine the free gas, the weight
in the momentum estimate, the range of the interaction, and the
error in the current.

\begin{samepage}
\subsection{Acknowledgments}
ChatGPT was used in the development of the proofs and in drafting
and revising the manuscript. In independent reviews, Claude Opus 5.6
suggested a uniqueness argument related to Bernstein quasianalyticity
along a sparse sequence of cutoffs, the extension to local Gibbs
states, and the example of shrinking time intervals following
\cref{t:large}. Gemini Carbon 4 emphasized the stability hypothesis
and suggested the example of a jump in the inverse temperature in
\cref{s:scaled}. Further reports suggested the one-particle test in
\cref{p:free}, the small-box example, and the explicit comparison of
the two orders of limits. They also helped clarify the dependence on
the cutoff in \cref{c:iterated}.
\end{samepage}

\section{Exponential moments and analyticity}\label{s:finite}

We begin the proof of \cref{t:main}(i) with the case of a homogeneous
grand-canonical Gibbs state, for which it suffices to consider two
particles. As a general state may assign zero mass to the two-particle
sector, we show in \cref{l:pair} how to isolate the interaction of
a single pair among an arbitrary number of particles.

\subsection{Reduction to a wave function}
Let $\Pi_n$ denote the orthogonal projection onto the $n$-particle
sector. Given $\psi\in\bigwedge^n L^2(\Lambda_L)$, we denote by
$\widehat\psi(P)$ its Fourier coefficient with respect to
$e_{p_1}\otimes\cdots\otimes e_{p_n}$, where
$P=(p_1,\ldots,p_n)\in(\Lambda_L^*)^n$. Since $n_p$ acts in Fourier
space by multiplication by $\sum_{j=1}^n\id_{p_j=p}$, we have that
\begin{align}
 \sum_p e^{a|p|}\la\psi,n_p\psi\ra
 &=\sum_p e^{a|p|}\sum_P\sum_{j=1}^n
       \id_{p_j=p}|\widehat\psi(P)|^2\notag\\
 &=\sum_P\pa*{\sum_{j=1}^n e^{a|p_j|}}|\widehat\psi(P)|^2
 \eqqcolon\|\psi\|_{a,n}^2. \label{e:fourier}
\end{align}
Here, we may first truncate the sum over $p$ and then apply the
monotone convergence theorem. Since each $n_p$ preserves particle
number, writing $\Pi_n\Gamma\Pi_n=\sum_k r_k|\psi_k\ra\la\psi_k|$
in an eigenbasis and omitting the zero eigenvalues, we obtain
\begin{align}
 L^\d\M_a(\Gamma)
 &=\sum_{m\geq 0}\sum_p e^{a|p|}\Tr(\Pi_m\Gamma\Pi_m n_p)
 \geq\sum_k r_k\|\psi_k\|_{a,n}^2. \label{e:positivity}
\end{align}
In particular, we need not suppose that $\Gamma$ commutes with $\Num$.

\begin{lemma}\label{l:analytic}
Let $n\geq1$ and $a>0$. If $\|\psi\|_{a,n}<\infty$, then $\psi$
has a jointly real analytic representative on $\Lambda_L^n$.
\end{lemma}

\begin{proof}
Let $0<r<a/(2n)$. By the Cauchy--Schwarz inequality, followed by
the arithmetic-geometric mean inequality, we have
\begin{align}
 \sum_P e^{r\sum_j|p_j|}|\widehat\psi(P)|
 &\leq\pa*{\sum_P e^{\frac an\sum_j|p_j|}|\widehat\psi(P)|^2}^{1/2}
       \pa*{\sum_P e^{-(a/n-2r)\sum_j|p_j|}}^{1/2}\notag\\
 &\leq\frac{\|\psi\|_{a,n}}{\sqrt n}
       \pa*{\sum_{p\in\Lambda_L^*}e^{-(a/n-2r)|p|}}^{n/2}<\infty .
\end{align}
Thus, the Fourier series of $\psi$ converges normally in the tube
$\max_{1\leq j\leq n}|\operatorname{Im}x_j|<r$.
\end{proof}

Suppose now that $Z=\Tr e^{-\beta(H-\mu\Num)}<\infty$ and consider
the grand-canonical Gibbs state $Z^{-1}e^{-\beta(H-\mu\Num)}$.
Every normalized eigenfunction $\psi$ of $H_2$ with eigenvalue $E$
occurs in a spectral decomposition of this state with weight
$Z^{-1}e^{-\beta(E-2\mu)}>0$. If $\M_a$ were finite for some $a>0$,
then by \eqref{e:positivity} and \cref{l:analytic}, $\psi$ would be
real analytic. By the eigenvalue equation,
\begin{equation}\label{e:two}
 \pa*{E+\frac12\Delta_1+\frac12\Delta_2}\psi(x_1,x_2)
 =W_L(x_1-x_2)\psi(x_1,x_2).
\end{equation}
The left-hand side would then be real analytic and vanish on the
nonempty open set $\dist(x_1,x_2)>R$, hence on the whole torus by
connectedness. We would deduce that $\psi$ vanishes on the nonempty
open set where $W_L(x_1-x_2)\neq0$, hence everywhere, a contradiction.
The same argument applies in the presence of a constant momentum
multiplier, since one only adds a first-order differential operator
with constant coefficients to the left-hand side of \eqref{e:two}.

\subsection{Reduction to a single interaction}
For $n$ sufficiently large compared to $L^\d$, there are no
configurations in which all pairs of particles are at distance greater
than $R$. We therefore take a difference in each of the first two
variables. In order to apply the following lemma to local Gibbs
states in \cref{s:local}, we allow for a weight
$\beta\in L^\infty(\Lambda_L;\R)$, $\beta\geq\beta_*>0$ a.e., and set
\begin{equation}\label{e:weighted}
 U_\beta(x,y)\coloneqq\frac{\beta(x)+\beta(y)}2 W_L(x-y).
\end{equation}

\begin{lemma}\label{l:pair}
Suppose that \eqref{e:W} holds. Let $n\geq2$, $q\in\D'(\Lambda_L)$,
and
\begin{equation}\label{e:zero}
 U(X)\coloneqq\sum_{j=1}^n q(x_j)+\sum_{1\leq i<j\leq n}U_\beta(x_i,x_j).
\end{equation}
If $D,F$ are complex-valued, real analytic functions on $\Lambda_L^n$
satisfying $DU=F$ in $\D'(\Lambda_L^n)$, then $D\equiv0$.
\end{lemma}

\begin{proof}
We write $X=(x,y,Z)$, with $Z=(x_3,\ldots,x_n)$ (we omit $Z$ if
$n=2$). Given a function $u$ on $\Lambda_L^n$, we set
$u^{ij}\coloneqq u(x_i,y_j,Z)$, where $i,j\in\{0,1\}$ and
$x_0,x_1,y_0,y_1$ are independent variables. For a distribution,
we use the same notation for the pullback by the corresponding
coordinate projection. More precisely, we first integrate the test
function in the two unused variables and then apply $u$. Thus, we
never restrict a distribution to a diagonal.

The terms in $U$ other than $U_\beta(x,y)$ depend on at most one
of $x,y$. Thus, setting $D_*\coloneqq\prod_{i,j}D^{ij}$, we obtain
\begin{align}
 D_*\sum_{i,j}(-1)^{i+j}U_\beta(x_i,y_j)
 &=D_*(U^{00}-U^{01}-U^{10}+U^{11})\notag\\
 &=\sum_{i,j}(-1)^{i+j}F^{ij}\prod_{(k,l)\neq(i,j)}D^{kl}.
 \label{e:rectangle}
\end{align}
By the last equality, the left-hand side of \eqref{e:rectangle}
is real analytic.

Fix $v\in\Lambda_L$ such that $\dist(v,0)>R$. For $x_0,x_1$ close
to $0$ and $y_0,y_1$ close to $v$, all four interactions vanish.
It follows that \eqref{e:rectangle} vanishes identically. Next, fix
$x,y$ such that $W_L(x-y)\neq0$ and consider the configuration
\begin{equation}\label{e:fourpoints}
 (x_0,y_0,x_1,y_1)=(x,y,y+v,x+v).
\end{equation}
The four differences, in the order $00,01,10,11$, are $x-y,-v,v,y-x$.
By continuity and evenness of $W_L$, there is a neighborhood of
this configuration in which the two middle interactions vanish and
the other two values of $W_L$ have the same sign and modulus at
least $|W_L(x-y)|/2$. Since $\beta\geq\beta_*$ a.e., we have
\begin{equation}
 \left|\sum_{i,j}(-1)^{i+j}U_\beta(x_i,y_j)\right|
 \geq\beta_*|W_L(x-y)|\qquad\text{a.e.\ in this neighborhood}.
\end{equation}
It follows from \eqref{e:rectangle} that $D_*$ vanishes on this
neighborhood, hence identically by analyticity. If $D\not\equiv0$,
then each $D^{ij}$ is nonzero on a dense open set, since the
corresponding projection is surjective. On the nonempty intersection
of these four sets, we would have $D_*\neq0$, a contradiction.
\end{proof}

\subsection{Time integration}
\begin{proof}[Proof of \cref{t:main}(i)]
Suppose that the integral in \eqref{e:time} is finite. By the
particle-number assumption, there exist $n\geq2$ and a normalized
eigenvector $\psi$ of $\Pi_n\Gamma(0)\Pi_n$ with eigenvalue
$\lambda>0$. Since the evolution preserves particle number, it
follows from \eqref{e:positivity} that $\psi_t\coloneqq e^{-\ii tH_n}\psi$
satisfies
\begin{equation}
 \int_I\|\psi_t\|_{a,n}^2\dd t
 \leq\frac{L^\d}{\lambda}\int_I\M_a(\Gamma(t))\dd t<\infty.
\end{equation}
As we do not know a priori that $\psi\in\Dom(H_n)$, we test the
equation in time. Given $\eta\in C_c^\infty(I^\circ)$, let
$u_\eta\coloneqq\int_I\eta(t)\psi_t\dd t$. Applying the Cauchy--Schwarz
inequality to each Fourier coefficient in \eqref{e:fourier}, we find
\begin{equation}
 \|u_\eta\|_{a,n}^2+\|u_{\eta'}\|_{a,n}^2
 \leq\|\eta\|_{H^1(I)}^2\int_I\|\psi_t\|_{a,n}^2\dd t.
\end{equation}
Hence, $u_\eta$ and $u_{\eta'}$ are real analytic by
\cref{l:analytic}. Moreover, for $\varphi\in\Dom(H_n)$,
\begin{align}
 \la H_n\varphi,u_\eta\ra
 &=\ii\int_I\eta(t)\frac{d}{dt}\la\varphi,\psi_t\ra\dd t
 =-\ii\la\varphi,u_{\eta'}\ra.
\end{align}
By self-adjointness, $u_\eta\in\Dom(H_n)$, and therefore
\begin{equation}
 V_nu_\eta=-\ii u_{\eta'}+\frac12\sum_{j=1}^n\Delta_j u_\eta.
\end{equation}
Since the right-hand side is real analytic, it follows from
\cref{l:pair} with $\beta\equiv1$ and $q=0$ that $u_\eta\equiv0$.
Fixing $t\in I^\circ$ and taking an approximate identity centered
at $t$ in place of $\eta$, we deduce by strong continuity that
$\psi_t=0$. This contradicts $\|\psi_t\|_2=1$ and concludes the
proof, as the integrand in \eqref{e:time} is constant for a
stationary state.
\end{proof}

\begin{remark}\label{r:prescribe}
For $n=2$, the preceding proof amounts to replacing $\psi$ by
$u_\eta$ and $E\psi$ by $-\ii u_{\eta'}$ in \eqref{e:two}. This
case alone suffices for \cref{c:NY}. Note also that for any
prescribed time, we may choose the initial datum so that the
momentum distribution has finite exponential moments at that time.
Indeed, by unitarity, we may arrange that the state at the prescribed
time is a Slater determinant of finitely many plane waves.
\end{remark}
\section{Local Gibbs states}\label{s:local}

Even for two particles, the argument following \eqref{e:two} breaks
down for local Gibbs states. Indeed, for a bounded measurable inverse
temperature $\beta$, the term $\Div(\beta\nabla\psi)$ need not be a
function even if $\psi$ is real analytic. To prove \cref{t:main}(ii),
we use the fact that finiteness of an exponential moment would imply
analyticity of \emph{every} eigenfunction of the local Gibbs generator
in the sector under consideration. Using the equations satisfied by
finitely many such eigenfunctions, we show that the product of the
zeroth-order coefficient and a nontrivial real analytic determinant
is real analytic.

\subsection{Definition of the local Gibbs state}\label{s:forms}
Let $\beta,\zeta\in L^\infty(\Lambda_L;\R)$ and
$\xi\in L^\infty(\Lambda_L;\R^\d)$, with $\beta\geq\beta_*>0$ a.e.
Writing $P\coloneqq-\ii\nabla$, we define
\begin{align}
 K_1&\coloneqq-\frac12\Div(\beta\nabla)
        -\frac12(\xi\cdot P+P\cdot\xi)-\zeta,\notag\\
 K_n&\coloneqq\sum_{j=1}^n(K_1)_j+
              \sum_{1\leq i<j\leq n}U_\beta(x_i,x_j),\qquad K_0\coloneqq0,
 \label{e:local}
\end{align}
where $U_\beta$ is as in \eqref{e:weighted} and $P\cdot\xi$ acts on
$f$ by $P\cdot(\xi f)$. The canonical and grand-canonical
\emph{local Gibbs states} are, respectively,
\begin{equation}\label{e:G}
 \Gamma_n^\loc\coloneqq\frac{e^{-K_n}}{\Tr_n e^{-K_n}},
 \qquad
 \Gamma^\loc\coloneqq\frac{\bigoplus_{n\geq0} e^{-K_n}}
                           {\sum_{n\geq0}\Tr_n e^{-K_n}},
\end{equation}
where $\Tr_n$ denotes the trace on the $n$-particle sector.
We consider the grand-canonical state only when its partition function is finite.

To see the correspondence with \cite[(2.6), (2.8), (2.9), (2.16)]{NY},
we order the multipliers according to the conserved quantities and
evaluate them at macroscopic time zero, i.e.
\begin{equation}
 (\zeta,\xi,\beta)(x)=(\lambda^0,(\lambda^1,\lambda^2,\lambda^3),\lambda^4)(0,x/L).
\end{equation}
The volume factor in the exponent cancels the inverse volume in
the definition of the pairing. The momentum density accounts for
the symmetrized first-order term. Owing to the minus sign in front
of the energy density in \cite[(2.8)]{NY}, the contribution of
the potential energy to $K_n$ is
\begin{equation}
 \frac12\sum_{i\neq j}\beta(x_i)W_L(x_i-x_j)
 =\sum_{i<j}\frac{\beta(x_i)+\beta(x_j)}2W_L(x_i-x_j).
\end{equation}
We impose our assumptions directly on the multipliers. For instance,
continuous multipliers on the unit torus with strictly positive
inverse temperature satisfy these assumptions.

We define $K_1$ by the following sesquilinear form on $H^1(\Lambda_L)$,
\begin{align}
 \mathfrak{k}(f,g)
 &=\frac12\int_{\Lambda_L}\beta\nabla\bar f\cdot\nabla g
 -\frac12\int_{\Lambda_L}\xi\cdot(\bar f Pg+\ol{Pf}g)
 -\int_{\Lambda_L}\zeta\bar f g. \label{e:form}
\end{align}
To estimate the first-order term, we use the Cauchy--Schwarz and
Young inequalities to obtain
\begin{equation}
 \left|\Re\int_{\Lambda_L}\bar f\xi\cdot Pf\right|
 \leq\|\xi\|_\infty\|f\|_2\|\nabla f\|_2
 \leq\frac{\beta_*}4\|\nabla f\|_2^2+
        \frac{\|\xi\|_\infty^2}{\beta_*}\|f\|_2^2.
\end{equation}
Since the pair interaction is bounded for fixed $n$, the form norm
after a constant shift is equivalent to the $H^1$ norm on the
antisymmetric subspace. In particular, the form is closed and
$K_n\geq\frac{\beta_*}2 T_n-C_n$. By compactness of the embedding of
$H^1$ into $L^2$, $K_n$ has compact resolvent. By the min--max principle,
\begin{equation}
 0<\Tr_n e^{-K_n}\leq e^{C_n}\Tr_n e^{-\beta_*T_n/2}<\infty.
\end{equation}
For $W\geq0$, we can take $C_n=Cn$, so that the grand-canonical
partition function is finite by \eqref{e:ideal} below. We return to
this issue for the interactions of \cite{NY} in \cref{weak}.
Finally, the weak eigenvalue equation holds against arbitrary
smooth test functions. Indeed, by permutation invariance of the
form and antisymmetry of the eigenfunction, we may replace the
test function on both sides of the equation by its antisymmetrization.

\subsection{Recovery of the coefficients}
Given a smooth function $f$ on $\Lambda_L^n$, we write
\begin{equation}\label{e:row}
 \mathcal J f\coloneqq
 (\Delta_1 f,\ldots,\Delta_n f,\nabla_1 f,\ldots,\nabla_n f,f),
 \qquad m\coloneqq n+n\d+1,
\end{equation}
where we view the gradients as rows.

\begin{lemma}\label{l:jets}
Let $(\phi_k)_{k\geq1}$ be an orthonormal basis of
$\bigwedge^n L^2(\Lambda_L)$ consisting of real analytic functions.
There exist $k_1,\ldots,k_m$ such that the matrix $J$ with rows
$\mathcal J\phi_{k_j}$ satisfies $\det J\not\equiv0$.
\end{lemma}

\begin{proof}
Since completeness in $L^2$ does not allow us to approximate the
derivatives in \eqref{e:row} pointwise, we argue by duality.
Fix a product $O$ of $n$ pairwise disjoint open coordinate balls.
The restrictions to $O$ of the linear combinations of the $\phi_k$
are dense in $L^2(O)$. Indeed, given a function in $L^2(O)$, we may
extend it by antisymmetry to the disjoint permuted copies of $O$
and by zero elsewhere, expand it in the basis, and restrict the
expansion to $O$.

Suppose, to obtain a contradiction, that the maximum rank of the
family of rows at points of $O$ is $r<m$. By density and the last
entry of \eqref{e:row}, $r\geq1$. We may choose $r$ rows and $r$
columns such that the corresponding submatrix has nonvanishing
determinant on a nonempty open subset $O'\subset O$. After permuting
the columns, we may write these rows as $(A,B)$ with $A$ invertible.
Let $e$ be the first coordinate vector of $\C^{m-r}$ and set
\begin{equation}
 v\coloneqq\begin{pmatrix}-A^{-1}Be\\ e\end{pmatrix}.
\end{equation}
Then $v$ is real analytic in $O'$, and every row annihilates $v$
by maximality of $r$. Restoring the original order of the components
of $v$, we set $Qf\coloneqq(\mathcal J f)v$. For every
$\chi\in C_c^\infty(O')$ and every $f$ in the span of the $\phi_k$,
we have
\begin{equation}
 0=\la\chi,Qf\ra_{L^2(O')}=\la Q^*\chi,f\ra_{L^2(O)}.
\end{equation}
As $Q^*\chi$ is smooth and compactly supported in $O'$, we deduce
by density that $Q^*\chi=0$. Thus, $Qf=0$ in distributions on $O'$
for every $f\in L^2(O)$. In particular, for $X^\circ\in O'$, we
may apply $Q$ to each of the functions
\begin{equation}
 1,\qquad x_{j,k}-x^\circ_{j,k},\qquad
 \frac12(x_{j,1}-x^\circ_{j,1})^2
 \qquad(1\leq j\leq n,\ 1\leq k\leq\d),
\end{equation}
multiplied by a smooth cutoff supported in $O'$ and equal to one
near $X^\circ$. The corresponding rows in \eqref{e:row} evaluated
at $X^\circ$ are the standard basis vectors of $\C^m$. Hence,
$v(X^\circ)=0$, which contradicts the definition of $v$.
\end{proof}

\begin{proof}[Proof of \cref{t:main}(ii)]
In the canonical case, we fix the prescribed sector $n\geq2$, and in
the grand-canonical case, we fix any such sector. Let $(\phi_k)_k$ be
an orthonormal basis of eigenfunctions of $K_n$ with corresponding
eigenvalues $\lambda_k$. Suppose that $\M_a$ is finite for some
$a>0$. Since every Gibbs weight is strictly positive, it follows from
\eqref{e:positivity} and \cref{l:analytic} that all the $\phi_k$ are
real analytic.

For smooth $f$, expanding the $n$-particle form associated to
\eqref{e:form} and \eqref{e:local} in the sense of distributions, we find
\begin{align}
 K_n f&=\sum_{j=1}^n\br*{-\frac{\beta(x_j)}2\Delta_j f+
       \pa*{-\frac12\nabla\beta(x_j)+\ii\xi(x_j)}\cdot\nabla_j f}
       +U f,\notag\\
 U&=\sum_{j=1}^n\pa*{\frac{\ii}2\Div\xi(x_j)-\zeta(x_j)}
       +\sum_{i<j}U_\beta(x_i,x_j). \label{e:coeff}
\end{align}
Let $b$ denote the column of coefficients in the order of
\eqref{e:row}. Choosing $J$ as in \cref{l:jets} and setting
$D\coloneqq\det J$, we obtain
\begin{align}
 Jb&=(\lambda_{k_j}\phi_{k_j})_{j=1}^m,\notag\\
 Db&=(\adj J)(\lambda_{k_j}\phi_{k_j})_{j=1}^m. \label{e:adj}
\end{align}
Observe that in multiplying by the adjugate of $J$, we have only
multiplied distributions by smooth functions. In particular, we
have not divided by $D$, which may vanish. By the last component
of \eqref{e:adj}, $DU$ is real analytic on the whole torus.
Applying \cref{l:pair} with $q=\frac{\ii}2\Div\xi-\zeta$, we deduce
that $D\equiv0$, which contradicts our choice of $J$.
\end{proof}
\section{The set of exceptional times}\label{s:times}

In the proof of \cref{t:main}(i), we integrated the Schr\"odinger
equation against a test function in time. To prove \cref{th:time},
we replace the time derivative by a difference quotient. Suppose
that at times $t,t+h$ the $L^2$ norm of the wave function at
frequencies above $M$ is exponentially small in $M$. We need $|h|$
small to approximate the derivative, but not so small that division
by $h$ spoils the estimate for the discarded frequencies. Subtracting
the kinetic term from $\ii$ times the projected difference quotient,
we will approximate the potential term with an exponentially small
error in $H^{-2}$, possibly only along a sparse sequence of cutoffs.

\subsection{A uniqueness property}
In this subsection, $M$ tends to infinity along an arbitrary sequence.
The following uniqueness property is related to Bernstein
quasianalyticity (see e.g.\ \cite{BNS}).

\begin{samepage}
\begin{lemma}\label{lem:spread}
Let $B_M$ be holomorphic on a fixed tube about $\R^D$ and satisfy
$\sup_K|B_M|\leq C_K e^{C_K M}$ on every compact subset $K$ of the
tube. Suppose that for some $x\in\R^D$ and $r,c>0$,
\begin{equation}\label{e:smallball}
 \sup_{B(x,r)}|B_M|\leq Ce^{-cM}.
\end{equation}
Then there exist $\delta,C'>0$ such that
$\sup_{B(x,r+\delta)}|B_M|\leq C'e^{-c'M}$ with $c'=c/2$.
Moreover, if we fix $x$, $c$, the tube, and the growth bounds, we
may choose $\delta$ independently of $C$ in \eqref{e:smallball} and
uniformly for $r$ in a compact subinterval of $(0,\infty)$.
\end{lemma}
\end{samepage}

\begin{proof}
Let $e$ be a real unit vector and set
$f_M(\zeta)\coloneqq B_M(x+re+\zeta e)$. We fix $h>0$ smaller
than both the lower bound for $r$ and one fourth of the width
of the tube. For $|\zeta|\leq2h$, we have $|f_M|\leq C_0e^{C_0M}$
uniformly in $r,e$. Let $P_N$ denote the Taylor polynomial of $f_M$
about zero of degree $N=\lceil AM\rceil$. By the Cauchy estimates,
\begin{equation}
 \sup_{|\zeta|\leq h}|f_M(\zeta)-P_N(\zeta)|
 \leq C_0 e^{C_0M}\sum_{j>N}2^{-j}\leq C_0 e^{-cM},
\end{equation}
provided $A\log 2\geq C_0+c$. In particular,
$\sup_{[-h,0]}|P_N|\leq(C+C_0)e^{-cM}$.

To estimate $P_N$ to the right of zero, observe that the function
\begin{equation}
 w\mapsto w^{-N}P_N\pa*{\frac h2\pa*{\frac{w+w^{-1}}2-1}}
\end{equation}
is holomorphic for $|w|>1$, including at infinity, and bounded by
$\sup_{[-h,0]}|P_N|$ on the unit circle. By the maximum principle,
taking $w=\exp(\arcosh(1+2t/h))$, we obtain
\begin{equation}
 |P_N(t)|\leq(C+C_0)\exp\pa*{-cM+N\arcosh(1+2t/h)},\qquad 0\leq t\leq h .
\end{equation}
We now choose $0<\delta\leq h$ such that $A\arcosh(1+2\delta/h)<c/2$.
Since $N\leq AM+1$, $|P_N(t)|\leq C'e^{-cM/2}$ for $0\leq t\leq\delta$.
The assertion follows by adding the bound for the Taylor remainder
and taking the supremum over $e$.
\end{proof}

\begin{cor}\label{cor:unique}
Let $B_M$ satisfy the holomorphy and growth assumptions of
\cref{lem:spread}. Suppose that for some $0<p<\infty$ and every
compact $K\subset\R^D$,
\begin{equation}
 \|B_M-f\|_{L^p(K)}\leq C_K e^{-c_K M},\qquad
 \|\nabla B_M\|_{L^\infty(K)}\leq C_K(1+M)^{C_K},\qquad c_K>0.
\end{equation}
If $f$ vanishes a.e.\ on a ball, then $f=0$ a.e.\ on $\R^D$.
If $f$ is continuous and the first bound holds with $p=\infty$,
then the same conclusion holds without the gradient bound.
\end{cor}

\begin{proof}
Let $r_*$ be the supremum of the radii of balls about a fixed center
$x$ on which $f$ vanishes a.e. Suppose $0<r_*<\infty$ and set
$K=\ol{B(x,r_*+1)}$. For $r_*/2<r<r_*$, let $y\in B(x,r)$,
$m=|B_M(y)|$, and $D_M=\|\nabla B_M\|_{L^\infty(K)}$. Since
$|B_M|\geq m/2$ on the ball about $y$ of radius
$\frac12\min\{r_*-r,m/(1+D_M)\}$, we have
\begin{align}
 m^p\min\left\{(r_*-r)^D,\frac{m^D}{(1+D_M)^D}\right\}
 &\leq C_{D,p}\int_{B(x,r_*)}|B_M|^p
 \leq C e^{-pc_K M}.
\end{align}
According to which term realizes the minimum, we have
\begin{equation*}
 m\leq C(r_*-r)^{-D/p}e^{-c_KM}
 \quad\text{or}\quad
 m\leq C(1+D_M)^{D/(p+D)}e^{-pc_KM/(p+D)}.
\end{equation*}
Since $D_M$ grows at most polynomially in $M$, we deduce that
\begin{equation}
 \sup_{B(x,r)}|B_M|\leq C_r e^{-cM},\qquad
 c=\frac{pc_K}{2(p+D)}.
\end{equation}
Since $c$ is independent of $r$, we may choose the same $\delta$
in \cref{lem:spread} for all $r\in[r_*/2,r_*)$. Choosing $r$ such
that $r+\delta>r_*$, we deduce that $B_M$ converges uniformly to
zero on $B(x,r+\delta)$. Hence, $f=0$ a.e.\ on this ball, which
contradicts the definition of $r_*$. In the case of locally uniform
approximation, we may apply \cref{lem:spread} directly. The periodic
case follows by lifting to Euclidean space.
\end{proof}

\subsection{An estimate at two times}
Fix $n\geq2$ and write $T=T_n$, $V=V_n$. Let $P_M$ be the orthogonal
projection onto the Fourier modes satisfying $\max_j|p_j|\leq M$
and $Q_M\coloneqq1-P_M$. All the estimates in this subsection are
at fixed $L,n$.

\begin{lemma}\label{lem:two}
Assume \eqref{e:W}. Let $\psi_t=e^{-\ii tH_n}\psi$, with
$\|\psi\|_2=1$. Fix $t\in\R$, $c>0$, and $0<\eta\leq1/4$.
There do not exist sequences $M\to\infty$ and $h=h_M\in\R$ such that
\begin{equation}\label{eq:hits}
 e^{-cM/2}\leq |h|\leq e^{-\eta cM},\qquad
 \max\{\|Q_M\psi_t\|_2,\|Q_M\psi_{t+h}\|_2\}\leq e^{-cM}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose otherwise. Set $D\coloneqq\psi_t$, $D_M\coloneqq P_M D$, and
\begin{equation}
 F_M\coloneqq\frac{\ii}{h}P_M(\psi_{t+h}-D)-TD_M .
\end{equation}

\emph{Approximation of the potential term.}
We claim that
\begin{equation}\label{eq:approx}
 \|F_M-VD_M\|_{H^{-2}}\leq
 C\pa*{|h|(1+M^2)+\frac{e^{-cM}}{|h|}}\leq C'e^{-\eta cM/2}.
\end{equation}
Indeed, writing $U_s=e^{-\ii sH_n}$, we have
\begin{align}
 F_M-VD_M
 &=\frac{\ii}h(P_M\psi_{t+h}-U_hD_M)
    +\frac1h\int_0^h H_n(U_s-1)D_M\dd s. \label{e:diff}
\end{align}
Since $P_M\psi_{t+h}-U_hD_M=U_h Q_MD-Q_M\psi_{t+h}$, the first
term is bounded in $L^2$ by $2e^{-cM}/|h|$. For the second, we
use that $H_n:L^2\to H^{-2}$ is bounded and that
$\|(U_s-1)D_M\|_2\leq |s|\|H_nD_M\|_2$ since $D_M\in\Dom(H_n)$.
Thus,
\begin{align}
 \norm{\frac1h\int_0^h H_n(U_s-1)D_M\dd s}_{H^{-2}}
 &\leq\frac C{|h|}\int_0^{|h|}s\|H_nD_M\|_2\dd s
 \leq C|h|(1+M^2).
\end{align}
Combining the two bounds in \eqref{e:diff} with \eqref{eq:hits},
we deduce \eqref{eq:approx}. In particular,
$\|F_M\|_{H^{-2}}\leq C$. Since $P_M F_M=F_M$, it follows that
$\|F_M\|_2\leq C(1+M^2)$. Applying the Cauchy--Schwarz inequality
to the Fourier series of $u=D_M,F_M$, we find
\begin{equation}
 |\p^\alpha u(X+\ii Y)|\leq C_\alpha(1+M)^{|\alpha|+n\d/2}
             e^{M\sum_j |y_j|}\|u\|_2 .
\end{equation}
Thus, for each fixed $\alpha$, $|\p^\alpha u|$ grows at most
polynomially in $M$ on the real torus and at most exponentially
in $M$ on compact subsets of its complexification.

\emph{Elimination of the other interactions.}
With the notation of \cref{l:pair}, define on $\Lambda_L^{n+2}$
\begin{align}
 B&\coloneqq\sum_{i,j}(-1)^{i+j}V^{ij}
       =\sum_{i,j}(-1)^{i+j}W_L(x_i-y_j),\qquad
 A_M\coloneqq\prod_{i,j}D_M^{ij},\notag\\
 B_M&\coloneqq\sum_{i,j}(-1)^{i+j}F_M^{ij}
                              \prod_{(k,l)\neq(i,j)}D_M^{kl}.
\end{align}
Observe that $\|u^{ij}\|_{H^{-2}(\Lambda_L^{n+2})}\leq
C\|u\|_{H^{-2}(\Lambda_L^n)}$, since the two additional Fourier
variables are zero. Also, by duality,
$\|uv\|_{H^{-2}}\leq C\|u\|_{C^2}\|v\|_{H^{-2}}$. It follows
from \eqref{eq:approx} that
\begin{align}
 \|B_M-BA_M\|_{H^{-2}}
 &\leq C\sum_{i,j}\norm{(F_M-VD_M)^{ij}}_{H^{-2}}
                 \prod_{(k,l)\neq(i,j)}\|D_M^{kl}\|_{C^2}\notag\\
 &\leq C e^{-\eta cM/3}. \label{eq:rectangle}
\end{align}
The argument does not require multiplication by $V$ to be bounded
on $H^{-2}$.

\emph{Vanishing of the product on a ball.}
As in the proof of \cref{l:pair}, $B$ vanishes on an open set and
takes the value $2W_L(x-y)\neq0$ at \eqref{e:fourpoints}. We lift
the functions to $\R^q$, where $q=(n+2)\d$, and fix an interior
point $X_0$ of $\{B=0\}$. Let $r$ be the largest radius such that
$B$ vanishes on $B(X_0,r)$. Then $0<r<\infty$.

Let $\varphi\in C_c^\infty(B(0,1))$ be nonnegative with integral
one, and set $\varphi_\sigma\coloneqq\sigma^{-q}\varphi(\cdot/\sigma)$.
For $r'\in[r/2,r)$ and $\sigma$ smaller than both $r-r'$ and the
injectivity radius, $\varphi_\sigma*(BA_M)=0$ on $B(X_0,r')$.
Hence, on this ball,
\begin{align}
 |B_M|
 &\leq |B_M-\varphi_\sigma*B_M|
       +|\varphi_\sigma*(B_M-BA_M)|\notag\\
 &\leq C\sigma\|\nabla B_M\|_\infty+
       C\sigma^{-q/2-2}e^{-\eta cM/3}, \label{e:smooth}
\end{align}
where we have used \eqref{eq:rectangle} and the bound
$\|\varphi_\sigma\|_{H^2}\leq C\sigma^{-q/2-2}$ for $\sigma\leq1$.
Let $\sigma=e^{-\alpha M}$ with $0<\alpha<\eta c/(3(q/2+2))$.
Since $\|\nabla B_M\|_\infty$ grows at most polynomially in $M$,
it follows from \eqref{e:smooth} that $\sup_{B(X_0,r')}|B_M|\leq
Ce^{-c'M}$ for some $c'>0$ independent of $r'$ and all sufficiently large $M$. The
condition $\sigma<r-r'$ only affects how large we take $M$.

By \cref{lem:spread}, we may increase $r'$ by an amount independent
of $r'$ at the expense of replacing $c'$ by $c'/2$. For $r'$ close
enough to $r$, the enlarged ball contains a point where $B\neq0$,
by maximality of $r$. By continuity, there is a subball on which
$B$ has constant sign and $|B|\geq\delta>0$. We may assume that
this subball lies in a coordinate chart. Let $\chi$ be a nonnegative
smooth function supported in this last ball and equal to one on
a smaller ball. Testing \eqref{eq:rectangle} against $\chi\ol{A_M}$,
we obtain
\begin{align}
 \delta\int\chi|A_M|^2
 &\leq\left|\int\chi\ol{A_M}B_M\right|
     +C e^{-\eta cM/3}\|\chi\ol{A_M}\|_{H^2}
 \leq C'e^{-c'M} \label{e:prodsmall}
\end{align}
for some $c'>0$, since the real derivatives of $A_M$ grow at most
polynomially.

\emph{Conclusion of the proof.}
Let $A\coloneqq\prod_{i,j}D^{ij}$. Since we only know that $D$
belongs to $L^2$, we estimate $A_M-A$ in $L^{1/2}$. Expanding the
difference of the two products by telescoping, using the subadditivity
of the square root, and applying H\"older's inequality, we find
\begin{align}
 \int|A_M-A|^{1/2}
 &\leq C\|D_M-D\|_2^{1/2}(\|D_M\|_2+\|D\|_2)^{3/2}
 \leq Ce^{-cM/2}.
\end{align}
Let $B'$ be the ball on which $\chi=1$. By \eqref{e:prodsmall},
\begin{equation}
 \int_{B'}|A|^{1/2}
 \leq\int_{B'}|A-A_M|^{1/2}
      +|B'|^{3/4}\pa*{\int\chi|A_M|^2}^{1/4}
 \xrightarrow[M\to\infty]{}0.
\end{equation}
Applying \cref{cor:unique} to $A_M$ with $p=1/2$, we conclude
that $A=0$ a.e.\ on $\Lambda_L^{n+2}$.

On the other hand, since $\|D\|_2=1$, the set of $Z$ for which
$g(x,y)\coloneqq\id_{\{D(x,y,Z)\neq0\}}$ has positive integral
has positive measure. For each such $Z$, using normalized Haar
measures and applying Jensen's inequality twice, we find
\begin{align}
 \int\prod_{i,j}g(x_i,y_j)\dd x_0\dd x_1\dd y_0\dd y_1
 &=\int\pa*{\int g(x_0,y)g(x_1,y)\dd y}^2\dd x_0\dd x_1\notag\\
 &\geq\pa*{\int\pa*{\int g(x,y)\dd x}^2\dd y}^2
 \geq\pa*{\int g}^4>0.
\end{align}
For $n=2$, we omit $Z$ in the preceding argument. We conclude that
$A$ is nonzero on a set of positive measure, a contradiction.
\end{proof}

\subsection{A covering argument}
\begin{proof}[Proof of \cref{th:time}]
We choose $n,\psi,\lambda$ as in the proof of \cref{t:main}(i).
On the $n$-particle sector, $\sum_{|p|>M}n_p\geq Q_M$. Hence,
\begin{equation}\label{eq:sector}
 \lambda\|Q_M\psi_t\|_2^2\leq L^\d\tails_t(M)
 \leq L^\d e^{-aM}\M_a(t).
\end{equation}

Suppose $\{\M_a\leq K\}$ has an accumulation point $t$.
Since the finite partial sums defining $\M_a$ are continuous,
$\M_a(t)\leq K$ by lower semicontinuity. Let $h_j\to0$ be such
that $h_j\neq0$ and $\M_a(t+h_j)\leq K$. Setting $c=a/4$ and
$M_j=3c^{-1}\log(1/|h_j|)$, we obtain from \eqref{eq:sector}
\begin{equation}
 |h_j|=e^{-cM_j/3},\qquad
 \max_{s\in\{t,t+h_j\}}\|Q_{M_j}\psi_s\|_2
 \leq(L^\d K/\lambda)^{1/2}e^{-2cM_j}\leq e^{-cM_j}
\end{equation}
for $j$ sufficiently large. This contradicts \cref{lem:two} with
$\eta=1/4$. Thus, $\{\M_a\leq K\}$ is locally finite. Since every
time at which some exponential moment is finite belongs to one of
these sets with $a=1/j$ and $j,K\in\N$, the assertion of countability
follows.

Next, let $c>0$ and let $I$ be a bounded interval. For $M\in\N$, set
\begin{equation}
 E_M\coloneqq\{t\in I:\|Q_M\psi_t\|_2\leq e^{-cM}\}.
\end{equation}
Given $s>0$, choose $0<\eta<\min\{s/2,1/4\}$ and let
\begin{equation}
 S_M\coloneqq\{t\in E_M:|t-t'|\notin[e^{-cM/2},e^{-\eta cM}]
                      \text{ for all }t'\in E_M\}.
\end{equation}
By \cref{lem:two}, every fixed $t$ belongs to $E_M\setminus S_M$
for at most finitely many $M$. In particular,
$\limsup_M E_M\subset\limsup_M S_M$. Observe that we do not need
any uniformity in $t$ in \cref{lem:two}.

We partition $I$ into at most $1+|I|e^{\eta cM}$ intervals of length
at most $e^{-\eta cM}$. By definition of $S_M$, any two points of
$S_M$ in the same interval are at distance less than $e^{-cM/2}$.
Consequently, the $s$-dimensional Hausdorff content at scale
$e^{-cm/2}$ satisfies
\begin{equation}
 \Hil^s_{e^{-cm/2}}\pa*{\limsup_M E_M}
 \leq C_s\sum_{M\geq m}(1+|I|e^{\eta cM})e^{-scM/2}
 \xrightarrow[m\to\infty]{}0.
\end{equation}
Since $s>0$ was arbitrary, the limsup set has Hausdorff dimension
zero, as does the union over $c=1/j$, $I=[-k,k]$, with $j,k$ positive integers.
Fix $t$ outside this union and $b>0$. Choosing $j$ such that
$2/j<b$ and $k$ such that $t\in[-k,k]$, we have $t\notin E_m$ for
all sufficiently large integers $m$. By monotonicity of the tail
and \eqref{eq:sector}, for all sufficiently large real $M$,
\begin{align}
 e^{bM}\tails_t(M)
 &\geq e^{bM}\tails_t(\lceil M\rceil)
 \geq\frac{\lambda}{L^\d}\exp\pa*{bM-\frac2j\lceil M\rceil}
 \xrightarrow[M\to\infty]{}+\infty .
\end{align}
Integrating over any measurable set of positive measure and applying
Fatou's lemma along an arbitrary sequence $M\to\infty$, we obtain
the last assertion.
\end{proof}

It remains to justify the assertion in \cref{r:sparse}. Fix $n\geq2$ and consider the
unit sphere of $\bigwedge^n L^2(\Lambda_L)$. For a unit vector $\psi$,
let $\tails_t$ denote the tail for the pure state with initial wave
function $\psi$. For fixed $m$, $\tails_t(m)$ is continuous in
$\psi,t$ since $\sum_{|p|>m}n_p\leq n$ on this sector. Given
$q\in\mathbb Q$ and an integer $k\geq1$, the set of $\psi$ such that
$\tails_q(m)<e^{-m^2}$ for some integer $m\geq k$ is therefore open.
This set is dense, since it contains the images under $e^{\ii qH_n}$
of the normalized antisymmetric trigonometric polynomials. By the
Baire category theorem, we may choose $\psi$ in the intersection
over all $q,k$. For this $\psi$, the set
\begin{equation*}
 \bigcap_{k\geq1}\bigcup_{\substack{m\in\N\\m\geq k}}
 \{t\in\R:\tails_t(m)<e^{-m^2}\}
\end{equation*}
is a dense $G_\delta$, since it contains $\mathbb Q$. By another
application of the Baire category theorem, it is uncountable.
At each such time, $\liminf_{M\to\infty}e^{bM}\tails_t(M)=0$ for every
$b>0$. On the other hand, by \cref{th:time}(i), there are at most
countably many times $t$ at which $\M_a(t)<\infty$ for some $a>0$.

\section{The thermodynamic limit}\label{s:large}

The weight $\lambda$ in \eqref{eq:sector} may tend to zero as
$L\to\infty$. We therefore use the equation for the two-particle
density matrix, in which the interaction between the two particles
plays the role of the right-hand side of \eqref{e:two}. We treat
the interactions with the other particles much as we do the kinetic
energy.

Let $L\to\infty$ along a sequence. Given a state $\Gamma_L(0)$ and
an interval $I_L=[t_L,t_L+\tau_L]$ with $\liminf_{L\to\infty}\tau_L>0$,
we define the measure
\begin{equation}\label{e:nu}
 \nu_L\coloneqq\frac1{\tau_L L^\d}\int_{I_L}
       \sum_{p\in\Lambda_L^*}N_p(\Gamma_L(t))\delta_p\dd t .
\end{equation}
By conservation of particle number, its mass is
$L^{-\d}\Tr(\Gamma_L(0)\Num)$. For a stationary state, we can omit
the time average.

\Needspace*{3\baselineskip}
\begin{thm}\label{t:large}
Let $W$ be fixed and satisfy \eqref{e:W}. Suppose that the measures
\eqref{e:nu} are tight and
\begin{equation}\label{e:dens}
 0<\liminf_{L\to\infty}\nu_L(\R^\d)
 \leq\limsup_{L\to\infty}\nu_L(\R^\d)<\infty .
\end{equation}
Then every subsequential weak limit $\nu$ of $(\nu_L)_L$ satisfies
\begin{equation}\label{eq:limtail}
 \lim_{M\to\infty}e^{bM}\nu(\{|p|>M\})=+\infty
 \qquad\text{for every } b>0.
\end{equation}
In particular, $\int e^{a|p|}\dd\nu(p)=+\infty$ for every $a>0$.
Moreover, for every sequence $M_L\to\infty$ and every $a>0$,
\begin{equation}\label{e:cut}
 \lim_{L\to\infty}\int_{|p|\leq M_L}e^{a|p|}\dd\nu_L(p)=+\infty .
\end{equation}
\end{thm}

A uniform bound on the mean kinetic energy per unit volume suffices
for tightness. We impose no spatial homogeneity assumption and no
restriction on $t_L$. In particular, the interval may be of length
$T_0L$ or of fixed microscopic length. In the former case, the time
average of the derivative of a uniformly bounded observable tends
to zero. In the latter case, we must retain this term in the equation.

To see why we require $\liminf_{L\to\infty}\tau_L>0$, fix $k>0$
and consider as initial datum the normalized Slater determinant
of the $n_L$ plane waves with $|p|\leq k$. By continuity in trace norm,
we may choose $0<\tau_L\leq L^{-1}$ such that, for $0\leq t\leq\tau_L$,
\begin{align*}
 \sum_p|N_p(\Gamma_L(t))-N_p(\Gamma_L(0))|
 &\leq\sum_p\Tr\pa*{|\Gamma_L(t)-\Gamma_L(0)|n_p}\\
 &=n_L\|\Gamma_L(t)-\Gamma_L(0)\|_1\leq n_L/L .
\end{align*}
Here, $\|\cdot\|_1$ denotes the trace norm, and we have used
conservation of particle number. Since $n_L/L^\d$ is bounded,
taking $I_L=[0,\tau_L]$ and passing to the limit in the Riemann
sum at time zero, we obtain
\begin{equation*}
 \nu_L\rightharpoonup (2\pi)^{-\d}\id_{\{|p|\leq k\}}\dd p.
\end{equation*}
Thus, the measures are tight and satisfy \eqref{e:dens}, but
\eqref{eq:limtail} fails. Moreover, \eqref{e:cut} fails for
$M_L=\sqrt{\log L}$, since for any fixed $a>0$,
\begin{equation*}
 \int_{|p|\leq M_L}e^{a|p|}\dd\nu_L(p)
 \leq\frac{n_L}{L^\d}\pa*{e^{ak}+\frac{e^{aM_L}}L}=O(1).
\end{equation*}

\subsection{Compactness}\label{s:compact}
We fix a subsequence along which $\nu_L\rightharpoonup\nu$ and set
$\rho\coloneqq\nu(\R^\d)>0$. Passing to a further subsequence, we
may assume that $\tau_L^{-1}\to\ell\in[0,\infty)$. Since $n_p$ and $H$ commute
with the particle-number projections, replacing $\Gamma_L(0)$ by
$\sum_n\Pi_n\Gamma_L(0)\Pi_n$ leaves every $N_p(\Gamma_L(t))$,
hence $\nu_L$, unchanged. We make this replacement throughout the proof.

We denote by $\av{A}_{L,s}$ the expectation of $A$ at time
$t_L+s\tau_L$, averaged over translations of $\Lambda_L$ with
respect to normalized Haar measure. This averaging leaves $N_p$
unchanged. If we integrated a time derivative over $I_L$, we
would need estimates at the endpoints, whereas \eqref{e:nu} only
controls the tail on average. We therefore fix
$0\leq\chi\in C_c^\infty((0,1))$ of integral one and set
\begin{equation}\label{e:weights}
 \omega_L(A)\coloneqq\int_0^1\chi(s)\av{A}_{L,s}\dd s,\qquad
 \sigma_L(A)\coloneqq\int_0^1\chi'(s)\av{A}_{L,s}\dd s .
\end{equation}
Writing $c_\pm=\int_0^1(\chi')_\pm$, we have
$\sigma_L=c_+\omega_L^+-c_-\omega_L^-$, where $\omega_L^\pm$ are
defined as $\omega_L$ with $\chi$ replaced by $(\chi')_\pm/c_\pm$.
Let $\theta_L$ denote any of the three states $\omega_L,\omega_L^\pm$.
By conservation of particle number and boundedness of the weights,
\begin{equation}\label{e:dom}
 \lambda_L\coloneqq\frac1{L^\d}\sum_p\theta_L(n_p)\delta_p
 \leq C_\chi\nu_L,\qquad
 \lambda_L(\R^\d)=\nu_L(\R^\d).
\end{equation}
By tightness, we may suppose that on a common subsequence each
$\lambda_L$ converges weakly to a measure $\lambda\leq C_\chi\nu$ of
mass $\rho$. We suppress the dependence of $\lambda_L,\lambda$ on
the state. Since $0\leq n_p\leq 1$, for any nonnegative
$\varphi\in C_c(\R^\d)$, we have
\begin{equation}\label{e:pauli}
 \int\varphi\dd\lambda
 \leq\lim_{L\to\infty}\frac1{L^\d}\sum_{p\in\Lambda_L^*}\varphi(p)
 =\frac1{(2\pi)^\d}\int_{\R^\d}\varphi(p)\dd p.
\end{equation}

We recall the canonical anticommutation relations
\begin{equation}\label{e:car}
 a(f)=\int\ol{f(x)}a_x\dd x,\qquad
 \{a(f),a(g)^*\}=\la f,g\ra,\qquad \{a(f),a(g)\}=0,
\end{equation}
from which, taking $g=f$ and using positivity, we deduce that
$\|a(f)\|\leq\|f\|_2$. Here, we understand $a_x$ in the sense of
distributions. For $L$ sufficiently large, we identify compactly
supported functions $f,g$ on $\R^\d$ with functions on the centered
fundamental cube. Writing $\widehat f(p)=\int e^{-\ii p\cdot x}f(x)\dd x$
and using translation invariance, we find
\begin{align}
 \theta_L(a(f)^*a(g))
 &=\frac1{L^\d}\sum_{p,q}\widehat f(p)\ol{\widehat g(q)}
                          \theta_L(a_p^*a_q)\notag\\
 &=\int\widehat f(p)\ol{\widehat g(p)}\dd\lambda_L(p).
 \label{e:two-point}
\end{align}
Indeed, translating by $y$ multiplies $\theta_L(a_p^*a_q)$ by a
character which is nonconstant if $p\neq q$.

Passing to a further subsequence, we may assume that the expectations
of all polynomials in the creation and annihilation operators with
compactly supported $L^2$ arguments converge for each of the three
states. Indeed, on each cube of an increasing sequence exhausting
$\R^\d$, we choose a countable dense set of $L^2$ functions. We
first apply a diagonal argument to their union and then approximate
one factor at a time using \eqref{e:car}. The limit $\theta$ is
positive, normalized, and translation invariant, and extends in the
same way to $L^2(\R^\d)$ arguments. Passing to the limit in
\eqref{e:two-point} for smooth compactly supported functions and
using \eqref{e:pauli} and Plancherel's theorem, we deduce that
\begin{equation}\label{e:limtwo}
 \theta(a(f)^*a(g))=\int\widehat f(p)\ol{\widehat g(p)}\dd\lambda(p),
 \qquad f,g\in L^2(\R^\d).
\end{equation}
We denote by $\omega,\omega^\pm$ the limits of $\omega_L,\omega_L^\pm$.
By \eqref{e:weights}, $\sigma_L$ converges to
$\sigma\coloneqq c_+\omega^+-c_-\omega^-$.

We will write $\theta(A)=\la\Omega,A\Omega\ra$. More precisely, we
endow the space of polynomials in the fields with the sesquilinear
form $\la A\Omega,B\Omega\ra=\theta(A^*B)$ and complete the quotient
by its null space. Here, $\Omega$ denotes the class of the identity.
By \eqref{e:car}, left multiplication by $a(f)$ and $a(f)^*$ has
norm at most $\|f\|_2$ on this space. We use the analogous notation
$\Omega_L$ at finite volume.

\subsection{The equation for the two-particle density matrix}\label{s:hier}
For $f_1,f_2,g_1,g_2\in C_c^\infty(\R^\d)$, set
\begin{equation}\label{e:tests}
 A\coloneqq a(g_1)^*a(g_2)^*a(f_2)a(f_1),\qquad
 \mathcal G_\theta(f_1,f_2;g_1,g_2)\coloneqq\theta(A).
\end{equation}
Writing $X=(x_1,x_2)$ and $Y=(y_1,y_2)$, let
$F(X)=f_1(x_1)f_2(x_2)$ and $G(Y)=g_1(y_1)g_2(y_2)$.
We translate the four test functions independently, with the convention
$f_u(x)=f(x-u)$. Omitting the arguments, we claim that
\begin{equation}\label{eq:weak}
 K_\omega+B_\omega+J_\omega=-\ii\ell \mathcal G_\sigma,
\end{equation}
where the kinetic term is given by
\begin{align}
 2K_\omega
 &=-\mathcal G_\omega(\Delta f_1,f_2;g_1,g_2)
   -\mathcal G_\omega(f_1,\Delta f_2;g_1,g_2)\notag\\
 &\phantom{=}+\mathcal G_\omega(f_1,f_2;\Delta g_1,g_2)
   +\mathcal G_\omega(f_1,f_2;g_1,\Delta g_2).
\end{align}
The term $B_\omega$ is due to the interaction between the two
particles and $J_\omega$ to their interaction with a third particle.
To define $J_\omega$, we have to evaluate the three-particle density
matrix at the same position of the third particle in both arguments.

\subsubsection{Computation at fixed particle number}
Let $\Pi_{\leq m}=\sum_{n=0}^m\Pi_n$. On each sector, $A$ preserves
$\Dom(H_n)$, since integration against two smooth functions and
insertion of two smooth factors preserve $H^2$. The commutator
$[A,T_n]$ is a sum of four bounded operators, obtained by replacing
each test function in turn by a constant times its Laplacian.
Since $V_n$ is bounded, $[A,H_n]$ extends to a bounded operator on
this sector. By $\ii\p_t\av{A}_t=\av{[A,H]}_t$ and translation
invariance of $H$,
\begin{align}
 \omega_L(\Pi_{\leq m}[A,H]\Pi_{\leq m})
 &=\frac{\ii}{\tau_L}\int_0^1\chi(s)\p_s
       \av{\Pi_{\leq m} A\Pi_{\leq m}}_{L,s}\dd s\notag\\
 &=-\frac{\ii}{\tau_L}\sigma_L(\Pi_{\leq m}A\Pi_{\leq m}).
 \label{e:finiteweak}
\end{align}
We first compute the derivative for vectors in $\Dom(H_n)$. By
density, the integrated identity holds for arbitrary vectors, hence
also for mixed states by spectral decomposition.

Let $\psi$ be a normalized $n$-particle wave function, $n\geq2$.
Writing $Z=(z_3,\ldots,z_n)$, we have
\begin{align}
 \psi_F(Z)&\coloneqq\big(a(f_2)a(f_1)\psi\big)(Z)
   =\sqrt{n(n-1)}\int\ol{F(X)}\psi(X,Z)\dd X,\notag\\
 \la\psi,A\psi\ra
 &=\la\psi_G,\psi_F\ra=\int\ol{F(X)}G(Y)\gamma_{2,n}(X;Y)\dd X\dd Y,
 \notag\\
 \gamma_{2,n}(X;Y)&\coloneqq n(n-1)\int\psi(X,Z)\ol{\psi(Y,Z)}\dd Z .
\end{align}
Since we will need the cancellation of the terms acting on $Z$ alone
also for the local Gibbs states of \cref{s:scaled}, we give the
computation for both forms. Let $\mathfrak q_n$ denote the form of
$H_n$ or of $K_n$ in \eqref{e:local}, extended by the same expression
to the full $H^1$ space.

By the definition of the adjoint, $A\psi$ is the orthogonal
projection of $\sqrt{n(n-1)}\,G\otimes\psi_F$ onto the antisymmetric
subspace. Since $\mathfrak q_n$ is invariant under permutations and
$\psi$ is antisymmetric, we have for $\psi\in H^1$
\begin{align}
 &\mathfrak q_n(A^*\psi,\psi)-\mathfrak q_n(\psi,A\psi)\notag\\
 &\qquad=\sqrt{n(n-1)}
 \big(\mathfrak q_n(F\otimes\psi_G,\psi)
       -\mathfrak q_n(\psi,G\otimes\psi_F)\big). \label{e:contraction}
\end{align}
If $\mathfrak q_Z$ denotes the form in the remaining variables
coming from the terms acting on $Z$ alone, their contributions
on the right-hand side cancel since
\begin{align}
 \sqrt{n(n-1)}\int\ol{F(X)}
   \mathfrak q_Z(\psi_G,\psi(X,\cdot))\dd X
 &=\mathfrak q_Z(\psi_G,\psi_F)\notag\\
 &=\sqrt{n(n-1)}\int G(Y)
   \mathfrak q_Z(\psi(Y,\cdot),\psi_F)\dd Y .
\end{align}
For smooth functions, these identities follow from Fubini's theorem.
The general case follows by density in $H^1$.

For $H_n$, we may now transfer the Laplacians in $X,Y$ to the test functions.
Writing $W_X=W_L(x_1-x_2)$ and similarly for $Y$, we have
\begin{equation}
 V_n(X,Z)-V_n(Y,Z)=W_X-W_Y+
 \sum_{i=1}^2\sum_{j=3}^n\big(W_L(x_i-z_j)-W_L(y_i-z_j)\big).
\end{equation}
Since the product of the two wave functions is symmetric in the
remaining variables, the $n-2$ terms in the sum over $j$ contribute equally.
For $n\geq3$, set
\begin{equation}
 \gamma_{3,n}(X,z;Y,z)\coloneqq n(n-1)(n-2)
       \int\psi(X,z,Z')\ol{\psi(Y,z,Z')}\dd Z' .
\end{equation}
Here, we use the slice of $\psi$ in one variable, defined for a.e.\ $z$.
We have shown that $\la\psi,[A,H_n]\psi\ra=K+B+J$, where
\begin{align}
 K&=-\frac12\int(\Delta_X-\Delta_Y)(\bar F G)\gamma_{2,n}(X;Y)\dd X\dd Y,
 \notag\\
 B&=\int\bar F G(W_X-W_Y)\gamma_{2,n}(X;Y)\dd X\dd Y,\notag\\
 J&=\sum_{i=1}^2\int\bar F G\big(W_L(x_i-z)-W_L(y_i-z)\big)
                       \gamma_{3,n}(X,z;Y,z)\dd X\dd Y\dd z .
 \label{e:three}
\end{align}
The formulas extend by continuity to $\psi\in L^2$ at fixed $n$.
We set $J=0$ for $n<3$ and $K=B=0$ for $n<2$. Averaging the sum
$K+B+J$ over the states in the sectors $n\leq m$ with their respective
weights, we recover the left-hand side of \eqref{e:finiteweak}.

\subsubsection{Evaluation at the position of the third particle}
For the moment, let $\theta_L=\omega_L$. We define
\begin{equation}\label{e:point}
 a_z\Omega_L\coloneqq L^{-\d/2}\sum_{p\in\Lambda_L^*}
                     e^{\ii p\cdot z}a_p\Omega_L,\qquad
 \|a_z\Omega_L\|^2=\lambda_L(\R^\d).
\end{equation}
Since the vectors $a_p\Omega_L$ are orthogonal for distinct $p$ and
$\lambda_L$ has finite mass, the series converges uniformly in $z$
in the Hilbert space of the state, and the norm identity follows.
Observe that \eqref{e:point} defines $a_z\Omega_L$ without
assuming that $a_z$ is a bounded operator.

Let $\varphi$ be a nonnegative, even, smooth compactly supported
function of integral one and set
$\varphi_{\eta,z}(x)=\eta^{-\d}\varphi((x-z)/\eta)$, periodized on
$\Lambda_L$. For any $D>0$,
\begin{align}
 \|(a_z-a(\varphi_{\eta,z}))\Omega_L\|^2
 &=\int|1-\widehat\varphi(\eta p)|^2\dd\lambda_L(p)\notag\\
 &\leq C\eta^2D^2\lambda_L(\R^\d)+4\lambda_L(\{|p|>D\}).
 \label{e:moll}
\end{align}
By \eqref{e:dom} and tightness, we may make the right-hand side
arbitrarily small uniformly in $L,z$ by choosing first $D$ large
and then $\eta$ small. In the limit state, it follows from
\eqref{e:limtwo} and dominated convergence that
$a(\varphi_{\eta,z})\Omega$ is Cauchy as $\eta\to0$. We denote
the limit by $a_z\Omega$. By \eqref{e:limtwo},
$\|a_z\Omega\|^2=\lambda(\R^\d)=\rho$. The same construction
applies to $\omega_L^\pm$ and $\omega^\pm$.

Let $\Omega_{L,\leq m}$ denote the vector corresponding to the
restriction of $\omega_L$ to $\{\Num\leq m\}$, without normalization,
and set $W_z(x)=W(x-z)$. The contribution of $W_L(x_1-z)$ to $J$
after averaging over the sectors $n\leq m$ is
\begin{equation}\label{e:zterm}
 \int\la a(g_2)a(g_1)a_z\Omega_{L,\leq m},
             a(f_2)a(W_z f_1)a_z\Omega_{L,\leq m}\ra\dd z .
\end{equation}
Indeed, moving the field at $z$ past the two annihilation operators
on each side introduces two minus signs, which cancel by \eqref{e:car}. For
$W_L(x_2-z)$, the second vector is
$a(W_z f_2)a(f_1)a_z\Omega_{L,\leq m}$. Integrating last in
$x_1=z$, we obtain for the contribution of $W_X$ to $B$
\begin{equation}\label{e:xterm}
 \int\ol{f_1(z)}\la a(g_2)a(g_1)\Omega_{L,\leq m},
                  a(W_z f_2)a_z\Omega_{L,\leq m}\ra\dd z .
\end{equation}
Thus, $a_z$ occurs at most once in each argument of the scalar
product and acts directly on $\Omega_{L,\leq m}$. For the terms
involving $Y$, we interchange $f$ and $g$, take the complex
conjugate, and change the sign. For fixed translations, the supports
of the test functions and $W$ restrict $z$ to a compact set. Hence,
for large $L$, the periodic and Euclidean potentials agree in the
integrands.

To justify these formulas, we first consider a pure state in the
$n$-particle sector. In \eqref{e:three}, $a_z\psi$ is the slice
$\sqrt n\,\psi(z,\cdot)$. Its mollification converges in $L^2$ in
$z$ with values in $L^2$ in the remaining variables. For a mixture,
we take the direct sum of the slices multiplied by the square roots
of the corresponding spectral weights. Since $n\leq m$, the same
convergence holds in the direct sum. By \eqref{e:moll}, for a.e.\ $z$,
the resulting vector agrees with $a_z\Omega_{L,\leq m}$ defined by
\eqref{e:point} for the restricted state. The integrals are well
defined by the Cauchy--Schwarz inequality and \eqref{e:car}.

For the restriction of $\omega_L$ to $\{\Num>m\}$, it follows
from translation invariance and the same orthogonality that
\begin{equation}
 \|\Omega_{L,>m}\|^2=\omega_L(\id_{\Num>m}),\qquad
 \|a_z\Omega_{L,>m}\|^2=L^{-\d}\omega_L(\Num\id_{\Num>m}).
\end{equation}
Both quantities tend to zero as $m\to\infty$ at fixed $L$. The
absolute values of the omitted contributions to \eqref{e:zterm}
and \eqref{e:xterm} are bounded, respectively, by
\begin{equation}
 C\sup_z\|a_z\Omega_{L,>m}\|^2,\qquad
 C\|\Omega_{L,>m}\|\sup_z\|a_z\Omega_{L,>m}\|.
\end{equation}
The kinetic term involves only bounded smeared fields, as does the
right-hand side of \eqref{e:finiteweak}, to which we apply the same
argument separately for $\omega_L^\pm$. Thus, we may remove the
particle-number cutoff at fixed $L$, replacing $\Omega_{L,\leq m}$
by $\Omega_L$ in \eqref{e:zterm}--\eqref{e:xterm}.

Next, we replace $a_z\Omega_L$ in \eqref{e:zterm} and \eqref{e:xterm}
by $a(\varphi_{\eta,z})\Omega_L$. By the Cauchy--Schwarz inequality,
the error is bounded by $C\sup_z\|(a_z-a(\varphi_{\eta,z}))\Omega_L\|$
uniformly in $L$, since the other vectors and operators have bounded
norms. For fixed $\eta$, we pass to the limit as $L\to\infty$ by
convergence on polynomials in the fields and dominated convergence
in $z$. Lastly, letting $\eta\to0$, we obtain \eqref{e:zterm} and
\eqref{e:xterm} with $\Omega$ in place of $\Omega_{L,\leq m}$.
Together with the other terms described above, these expressions
define $J_\omega$ and $B_\omega$, respectively. In particular, we
have mollified the two occurrences of $z$ in \eqref{e:zterm}
separately before passing to the limit, thereby avoiding restriction
of a weak limit to the diagonal. Passing to the limit in the kinetic
term and on the right-hand side of \eqref{e:finiteweak}, we conclude
the proof of \eqref{eq:weak}.

\subsection{Proof of \texorpdfstring{\cref{t:large}}{Theorem 5.1}}\label{s:exclude}

Suppose, to obtain a contradiction, that \eqref{eq:limtail} fails.
Then for some $b>0$ and some sequence $M\to\infty$,
\begin{equation}\label{e:sparse}
 \nu(\{|p|>M\})\leq Ce^{-bM}.
\end{equation}
We will apply \cref{cor:unique} first to $B_\omega$ and then to
$\mathcal G_\omega$, considered as functions of the four independent
translations of the test functions in \eqref{e:tests}.

\subsubsection{Approximation by functions with bounded Fourier support}
Let $P_M$ now denote the projection onto $\{|p|\leq M\}$ on
$L^2(\R^\d)$, $Q_M=1-P_M$. For $z\in\C^\d$, set
\begin{equation}
 a_z^M\coloneqq a(h_{M,z}),\qquad
 \widehat h_{M,z}(p)=\id_{|p|\leq M}e^{-\ii p\cdot\bar z}.
\end{equation}
Since $a$ is antilinear, $z\mapsto a_z^M$ is entire, with
$\|a_z^M\|\leq\|h_{M,z}\|_2\leq CM^{\d/2}e^{M|\operatorname{Im}z|}$
by Plancherel's theorem. For each of the three positive limit states
and $z\in\R^\d$, we deduce from \eqref{e:dom}, \eqref{e:limtwo}, and
\eqref{e:sparse}
\begin{align}
 \|a(Q_M f)\Omega\|^2
 &=\int_{|p|>M}|\widehat f(p)|^2\dd\lambda(p)
 \leq C\|f\|_1^2 e^{-bM},\notag\\
 \|(a_z-a_z^M)\Omega\|^2
 &=\lim_{\eta\to0}\int
     |\widehat\varphi(\eta p)-\id_{|p|\leq M}|^2\dd\lambda(p)
 =\lambda(\{|p|>M\})\leq Ce^{-bM}.
 \label{eq:car}
\end{align}
Observe that we use $a_z\Omega$ only for real $z$.

In $\mathcal G_\omega,\mathcal G_\sigma,K_\omega$, and $J_\omega$,
we replace $a(f)$ by $a(P_Mf)$ and $a_z\Omega$ by $a_z^M\Omega$
in each argument of the scalar products. For the first three
expressions, the error is $O(e^{-bM/2})$. Indeed, using \eqref{e:car},
we move $a(Q_Mf)$ to the right in the product of annihilation
operators, up to a sign, and apply \eqref{eq:car}. The same estimate
holds for the Laplacians of the test functions and for each of the
two states defining $\sigma$.

In \eqref{e:zterm}, we first replace $a_z\Omega$ by $a_z^M\Omega$,
making an error of $O(e^{-bM/2})$. To estimate the remaining error,
observe that for $u,v\in L^1\cap L^2$,
\begin{align}
 &\norm{a(u)a(v)a_z^M\Omega-a(P_Mu)a(P_Mv)a_z^M\Omega}
 \notag\\
 &\qquad\leq\|a_z^M\|\pa*{\|v\|_2\|a(Q_Mu)\Omega\|
                           +\|u\|_2\|a(Q_Mv)\Omega\|}\notag\\
 &\qquad\leq CM^{\d/2}e^{-bM/2}
                  \pa*{\|v\|_2\|u\|_1+\|u\|_2\|v\|_1}. \label{e:thirdcut}
\end{align}
For $v=W_z f_1$, the $L^1$ and $L^2$ norms are bounded by those of
$f_1$ times $\|W\|_\infty$. Also, $W_z f_1=0$ unless $z$ belongs
to the $R$-neighborhood of $\supp f_1$, the volume of which is
unchanged by translation. Since $\|a_z^M\Omega\|\leq\sqrt\rho$,
the error in the integral is $O(M^{\d/2}e^{-bM/2})$. Interchanging
the indices $1,2$ or taking adjoints, we find the same bound
for the other three terms.

We next show that the projected expressions are entire in the
translations with bounds $C_K e^{C_K M}$ on compact sets. For
$\mathcal G_\omega,\mathcal G_\sigma,K_\omega$, this follows by writing
$a(P_M f)=\int\ol{f(x)}a_x^M\dd x$ and transferring the translation
to $x$. For $J_\omega$, we cannot translate $W$ by a complex
vector. Recall, however, that in \eqref{e:zterm}, we project the
\emph{product} $W_z f_{1,u}$. For real $z,u$, we have
\begin{equation}
 a\big(P_M(W_z f_{1,u})\big)
 =\int W(x_1-z)\ol{f_1(x_1-u)}a_{x_1}^M\dd x_1 .
\end{equation}
Expanding the other three test functions in the same way and
making the change of variables $w=x_1-z$, we obtain, for zero
translations, the integral against $\bar F G$ of the kernel
\begin{equation}\label{e:entire}
 \int_{\R^\d}W(w)
 \la a_{\bar y_2}^M a_{\bar y_1}^M a_{\bar x_1-w}^M\Omega,
     a_{x_2}^M a_{x_1}^M a_{x_1-w}^M\Omega\ra\dd w .
\end{equation}
Here, we have used the antilinearity of the first argument of the
scalar product to write the analytic continuation in $X,Y$. Indeed,
for real $X,Y$, we recover the projected expression, and on compact
subsets of the complex domain, the integrand is bounded by
$CM^{3\d}e^{CM}|W(w)|$. We may therefore transfer each translation
from the test function to the corresponding argument of the kernel
and extend the resulting function of the translations analytically
to complex values. For the other three terms, we make the changes
of variables $w=x_2-z$, $w=y_1-z$, and $w=y_2-z$, respectively.

\subsubsection{Vanishing of the two-particle density matrix}
In deriving \eqref{e:entire}, we translated $z$ along with $x_1$,
leaving $W(x_1-z)$ unchanged. We cannot do the same for $W(x_1-x_2)$,
since we need to translate $x_1$ and $x_2$ independently. By
\eqref{eq:weak}, however,
\begin{equation}
 B_\omega=-K_\omega-J_\omega-\ii\ell \mathcal G_\sigma .
\end{equation}
By the preceding estimates, $B_\omega$ is continuous in the
translations and admits locally uniform exponential approximations
as in \cref{cor:unique}. If we translate the supports of $f_1,f_2$
to be at distance greater than $R$ from one another and likewise
for $g_1,g_2$, then $B_\omega=0$. Since these inequalities hold
on a nonempty open set of translations, it follows from
\cref{cor:unique} that $B_\omega$ vanishes identically.

We now keep the supports of $g_1,g_2$ at distance greater than $R$,
so that only the term involving $W(x_1-x_2)$ remains in $B_\omega$.
Since $W$ is continuous and not identically zero, we may choose
balls $U_1,U_2$ such that
$\inf_{\ol{U_1}\times\ol{U_2}}|W(x_1-x_2)|>0$. For a continuous
function $h$ supported in $U_1\times U_2$, set
\begin{equation}
 \mathcal L(h)\coloneqq
 \int\la a(g_2)a(g_1)\Omega,a(\ol{h(z,\cdot)})a_z\Omega\ra\dd z,
\end{equation}
where $\Omega$ corresponds to $\omega$. By \eqref{e:car},
\begin{align}
 |\mathcal L(h)|
 &\leq\sqrt\rho\,\|g_1\|_2\|g_2\|_2\int_{U_1}\|h(z,\cdot)\|_2\dd z
 \leq\sqrt\rho\,\|g_1\|_2\|g_2\|_2|U_1||U_2|^{1/2}\|h\|_\infty.
\end{align}
By \eqref{e:xterm} and the vanishing of $B_\omega$,
$\mathcal L(W(z-x)\ol{f_1(z)f_2(x)})=0$ for $f_j\in C_c^\infty(U_j)$.
To see that $\mathcal L(h)=0$, we approximate $h(z,x)/W(z-x)$
uniformly on $\ol{U_1}\times\ol{U_2}$ by polynomials in $z,x$ and
multiply by smooth cutoffs in $U_1,U_2$ equal to one on the
respective projections of $\supp h$. The resulting functions are
finite sums of products $\ol{f_1(z)f_2(x)}$. Multiplying by
$W(z-x)$, we thus obtain a sequence of functions in the kernel of
$\mathcal L$ converging uniformly to $h$. By the preceding bound,
$\mathcal L(h)=0$. In particular,
\begin{equation}
 0=\mathcal L(\ol{f_1\otimes f_2})
   =\la a(g_2)a(g_1)\Omega,a(f_2)a(f_1)\Omega\ra=\mathcal G_\omega,
\end{equation}
where $\int\ol{f_1(z)}a_z\Omega\dd z=a(f_1)\Omega$ by mollification.

If each of the four test functions has support of sufficiently
small diameter, then there is a nonempty open set of translations
for which $\supp f_j\subset U_j$ and the supports of $g_1,g_2$
are at distance greater than $R$ from one another. Applying
\cref{cor:unique} a second time, now to $\mathcal G_\omega$, we
deduce that $\mathcal G_\omega=0$ for all translations. By a
partition of unity and continuity in $L^2$, the same conclusion
holds for arbitrary $f_1,f_2,g_1,g_2\in L^2(\R^\d)$.

\subsubsection{Contradiction with positivity of the particle density}
Let $D\subset\R^\d$ be a cube and $(e_j)_{j\geq1}$ an orthonormal
basis of $L^2(D)$. Extending each $e_j$ by zero outside $D$, we set
$N_m=\sum_{j=1}^m a(e_j)^*a(e_j)$. Since $\mathcal G_\omega=0$,
it follows from \eqref{e:car} that
\begin{align}
 \omega(N_m)^2-\omega(N_m)
 &\leq\omega(N_m^2-N_m)\notag\\
 &=\sum_{i,j=1}^m\omega(a(e_i)^*a(e_j)^*a(e_j)a(e_i))=0 .
\end{align}
On the other hand, by \eqref{e:limtwo}, the monotone convergence
theorem, and Parseval's identity on $D$,
\begin{align}
 1\geq\lim_{m\to\infty}\omega(N_m)
 &=\int\sum_{j\geq1}|\widehat e_j(p)|^2\dd\lambda(p)
 =\int\|e^{\ii p\cdot x}\|_{L^2_x(D)}^2\dd\lambda(p)=|D|\rho .
\end{align}
This is impossible for $|D|>1/\rho$.
This proves \eqref{eq:limtail}. The divergence of the exponential
moments follows from $e^{aM}\nu(\{|p|>M\})\leq\int e^{a|p|}\dd\nu(p)$.

Finally, if \eqref{e:cut} were false, then along a subsequence the
truncated integrals would be bounded by some $C<\infty$. By
tightness and \eqref{e:dens}, we may further suppose that
$\nu_L\rightharpoonup\nu$. For $0\leq\varphi\in C_c(\R^\d)$ with
$\varphi\leq1$, we have
\begin{equation}
 \int\varphi(p)e^{a|p|}\dd\nu(p)
 =\lim_{L\to\infty}\int_{|p|\leq M_L}\varphi(p)e^{a|p|}\dd\nu_L(p)
 \leq C,
\end{equation}
since $\supp\varphi\subset\{|p|\leq M_L\}$ for $L$ sufficiently
large. Letting $\varphi$ increase to one, we deduce that
$\int e^{a|p|}\dd\nu(p)\leq C$, a contradiction.
This completes the proof of \cref{t:large}.\hfill$\square$

\begin{remark}\label{r:static}
In \cref{s:exclude}, we used time averaging only through
\eqref{eq:weak} and the domination in \eqref{e:dom} for each of
the three states. Consider now states at a single time with tight
momentum measures satisfying \eqref{e:dens}. If after spatial
averaging every limit state satisfies $K_\omega+B_\omega+J_\omega=0$
for all products of test functions, we may repeat the proof with
$\ell=0$ and $\lambda=\nu$. We will use this observation in \cref{s:scaled}.
\end{remark}
\section{Gibbs states in the thermodynamic limit}\label{s:end}

We verify the hypotheses of \cref{t:large} for homogeneous canonical
and grand-canonical Gibbs states. For local Gibbs states, we first
prove stability of the interaction weighted by the inverse temperature.
The argument at time zero requires an additional step, since these
states need not be stationary for $H$.

\subsection{Homogeneous Gibbs states}\label{s:hom}
We assume that $W$ is \emph{stable}, i.e.\ there exists $B\geq0$
such that
\begin{equation}\label{e:stable}
 \sum_{1\leq i<j\leq n}W(x_i-x_j)\geq-Bn
 \qquad\forall n\geq2,\quad x_1,\ldots,x_n\in\R^\d.
\end{equation}
For the decomposition of \cite[(2.18)]{NY}, \eqref{e:stable} holds
with $B=W_1(0)/2$. Indeed, we may drop $W_0\geq0$ and subtract the
diagonal terms in $\sum_{i,j}W_1(x_i-x_j)\geq0$.

To prove the same bound for $W_L$, we repeat the configuration in
$m^\d$ adjacent cubes of side length $L$. Since $L>2R$, the sum of
the interactions of each particle in an interior cube agrees with
the periodic sum, and no particle interacts with its own translates.
Denoting the energy in $\R^\d$ by $E_m$, we have
\begin{equation}\label{e:replicate}
 -Bn\leq m^{-\d}E_m=\sum_{i<j}W_L(x_i-x_j)+O_{L,n,W}(m^{-1}),
\end{equation}
since only $O_\d(m^{\d-1})$ boundary cubes contribute to the error.
Letting $m\to\infty$, we conclude that $\sum_{i<j}W_L(x_i-x_j)\geq-Bn$.

\Needspace*{3\baselineskip}
\begin{cor}\label{c:gibbs}
Assume \eqref{e:W} and \eqref{e:stable}. Fix $\beta>0$, $\mu\in\R$,
and $\alpha\in\R^\d$. Let $\Gamma_L$ be the Gibbs state proportional
to $e^{-\beta K}$, where
\begin{equation}
 K\coloneqq H-\alpha\cdot P_{\tot}-\mu\Num
\end{equation}
and $P_{\tot}$ denotes the total momentum. In the canonical ensemble,
we assume that $n/L^\d\to\rho_*\in(0,\infty)$, and in the grand-canonical
ensemble, we keep the above parameters fixed. In either case, every
subsequential weak limit of the momentum measures per unit volume
satisfies \eqref{eq:limtail}. Moreover, for every $a>0$ and every
$M_L\to\infty$,
\begin{equation}
 \frac1{L^\d}\sum_{\substack{p\in\Lambda_L^*\\ |p|\leq M_L}}
           e^{a|p|}N_p(\Gamma_L)\xrightarrow[L\to\infty]{}+\infty.
\end{equation}
\end{cor}

\begin{proof}
Throughout the proof, we let $V=L^\d$, $T=\bigoplus_n T_n$, and
$Z=\Tr e^{-\beta K}$ in the ensemble under consideration. All constants
are uniform for $L$ sufficiently large. Since $H$ commutes with
translations and preserves particle number, both states are stationary.
Hence, in order to apply \cref{t:large}, it suffices to prove that
\begin{equation}\label{e:aim}
 cV\leq\av{\Num}\leq CV,\qquad \av{T}\leq CV,
\end{equation}
where $c>0$. Indeed, $\int |p|^2\dd\nu_L(p)=2\av{T}/V$.

\emph{Upper bounds on the partition function.}
Using $|p|^2/2-\alpha\cdot p=|p|^2/4+|p-2\alpha|^2/4-|\alpha|^2$
and stability, we find
\begin{equation}\label{e:Klow}
 K\geq\frac12 T-C\Num.
\end{equation}
Recall that in the ideal grand-canonical gas each mode is
either empty or occupied by one particle. Consequently, for $s>0$ and
$b\in\R$,
\begin{align}
 \log\Tr_{\F_L} e^{-sT+b\Num}
 &=\sum_{p\in\Lambda_L^*}\log(1+e^{b-s|p|^2/2})\notag\\
 &\leq e^b\pa*{1+2\sum_{k\geq1}e^{-2\pi^2s k^2/L^2}}^\d
 \leq C_s e^b V, \label{e:ideal}
\end{align}
where we compared the sum with the Gaussian integral and used
$L\geq1$. Applying the min--max principle on each particle-number
sector, we deduce from \eqref{e:Klow}--\eqref{e:ideal} that
$Z<\infty$ for every $\beta>0$. Since $n\leq e^n$, we may increase
$b$ by one in \eqref{e:ideal} to obtain $\av{\Num}<\infty$.
Next, using that
\begin{equation*}
 |x|e^{-\beta x}\leq C_\beta\pa*{e^{-\beta x/2}+e^{-2\beta x}},
\end{equation*}
we find that $\av{|K|}<\infty$. It now follows from \eqref{e:Klow}
that $\av T\leq 2\av{|K|}+2C\av{\Num}<\infty$.

\emph{Lower bounds on the partition function.}
In the canonical case, it suffices to show that $\log Z\geq-CV$.
Since $n/V\to\rho_*$, we may choose a ball independent of $L$
containing at least $n$ lattice momenta for all $L$ sufficiently
large. Let $\Psi$ be the normalized Slater determinant formed from
$n$ distinct plane waves with momenta in this ball, and let $\pi$
denote the integral kernel of the orthogonal projection onto their
span. Expanding the determinant in the first two coordinates, we obtain
\begin{align}
 \gamma_{2,n}(x,y;x,y)
 &=\sum_{i<j}|e_{p_i}(x)e_{p_j}(y)-e_{p_j}(x)e_{p_i}(y)|^2\notag\\
 &=\pi(x,x)\pi(y,y)-|\pi(x,y)|^2
 =\pa*{\frac nV}^2-|\pi(x,y)|^2 .
\end{align}
It follows that
\begin{align}
 |\la\Psi,V_n\Psi\ra|
 &\leq\frac12\int_{\Lambda_L^2}|W_L(x-y)|\gamma_{2,n}(x,y;x,y)\dd x\dd y
 \leq\frac{n^2}{2V}\|W\|_{L^1}.
\end{align}
The remaining terms in the expectation of $K$ are $O(n)$. Hence, by
Jensen's inequality, $\log Z\geq-\beta\la\Psi,K\Psi\ra\geq-CV$.

In the grand-canonical case, we need a strictly positive lower
bound for $V^{-1}\log Z$. We choose $m\geq c_0V$ translates of a
fixed real-valued, smooth, $L^2$-normalized function of compact
support on a grid so that the supports are separated by more than
$R$, including across the boundary of the cube. For each subset $S$
of these translates, let $\Psi_S$ be the corresponding normalized
Slater determinant, with $\Psi_\varnothing$ the vacuum. The $\Psi_S$
are orthonormal and have zero interaction energy. Since the functions
are real-valued, the expectation of the momentum vanishes. Hence,
$\la\Psi_S,K\Psi_S\ra=k|S|$ for a fixed $k\in\R$. Applying Jensen's
inequality to each $\Psi_S$, we obtain
\begin{equation}\label{e:packets}
 Z\geq\sum_S\la\Psi_S,e^{-\beta K}\Psi_S\ra
 \geq\sum_S e^{-\beta k|S|}=(1+e^{-\beta k})^m\geq e^{cV},
 \qquad c>0 .
\end{equation}

\emph{Conclusion of the proof.}
Let $S=-\Tr(\Gamma_L\log\Gamma_L)$. We compare $\Gamma_L$, extended
by zero in the canonical case, with the ideal grand-canonical state.
More precisely, let $D=-sT+b\Num$ and let
$\Gamma_L=\sum_j r_j|u_j\ra\la u_j|$ be a spectral decomposition
over the positive eigenvalues. Applying Jensen's inequality twice, we find
\begin{align}
 \log\Tr_{\F_L} e^D
 &\geq\log\sum_j e^{\la u_j,Du_j\ra}
 \geq\sum_j r_j\log\frac{e^{\la u_j,Du_j\ra}}{r_j}
 =\av D+S. \label{e:entropy}
\end{align}
Using \eqref{e:ideal} with $s=\beta/4$, followed by \eqref{e:Klow},
we arrive at
\begin{align}
 \log Z&=S-\beta\av K
 \leq\frac\beta4\av T-b\av{\Num}+C_\beta e^b V-\beta\av K\notag\\
 &\leq-\frac\beta4\av T+(\beta C-b)\av{\Num}+C_\beta e^b V .
 \label{e:bounds}
\end{align}
The upper bounds in \eqref{e:aim} follow by taking $b=\beta C+1$
and using $\log Z\geq-C'V$. In the grand-canonical case, we now
choose $b<0$ such that $C_\beta e^b\leq c/2$, where $c$ is as in
\eqref{e:packets}. It follows from \eqref{e:packets} and
\eqref{e:bounds} that $(\beta C-b)\av{\Num}\geq cV/2$, as desired.
\end{proof}

For general initial data, to apply \cref{t:large} under
\eqref{e:stable}, it suffices to assume $cV\leq\av{\Num}_0\leq CV$
and $\av H_0\leq CV$. Indeed, by conservation of energy and particle number,
\begin{equation}\label{e:conserved}
 \av T_t\leq\av H_t+B\av{\Num}_t=\av H_0+B\av{\Num}_0.
\end{equation}
Thus, for the time averages, we need no estimates on higher moments.

\subsection{Local Gibbs states at the initial time}\label{s:scaled}
We consider the grand-canonical state \eqref{e:G} with multipliers
\begin{equation}\label{e:fields}
 (\zeta,\xi,\beta)(x)=(\zeta_0,\xi_0,\beta_0)(x/L),
 \qquad \beta_0\geq \beta_*>0\quad\text{a.e.},
\end{equation}
where $\zeta_0,\xi_0,\beta_0$ are fixed bounded measurable functions on
$\T^\d=\R^\d/\Z^\d$, with $\xi_0$ vector-valued. In addition to
\eqref{e:W}, assume the decomposition of \cite[(2.18)]{NY}
\begin{equation}\label{e:decomp}
 W=W_0+W_1,\qquad W_0\geq0,\qquad W_0(0)>0,\qquad
 W_1\ \text{positive definite}.
\end{equation}
Here, positive definiteness means that the matrices
$(W_1(x_i-x_j))_{i,j=1}^n$ are positive semidefinite for all
$n$ and all configurations. We continue to write $V=L^\d$ and
$T=\bigoplus_n T_n$.

If $W$ changes sign, we cannot deduce stability of $U_\beta$ by
multiplying \eqref{e:stable} by $\beta_*$. We will instead use the
variation of $\sqrt\beta$ over the range of the interaction. Let
\begin{equation}\label{e:variation}
 \epsilon_L\coloneqq\esssup_{\dist(x,y)\leq R}
          |\sqrt{\beta(x)}-\sqrt{\beta(y)}|.
\end{equation}
If $\beta_0$ is continuous, then $\epsilon_L\to0$ by uniform
continuity, without any smallness assumption on
$\max\beta_0/\min\beta_0-1$.

\Needspace*{3\baselineskip}
\begin{prop}\label{weak}
Assume \eqref{e:W}, \eqref{e:fields}, and \eqref{e:decomp}. There
exists $\epsilon_*>0$, depending only on $W$, its decomposition,
$R$, $\d$, and $\beta_*$, such that if $\limsup_{L\to\infty}\epsilon_L<\epsilon_*$,
then for all sufficiently large $L$, the grand-canonical local Gibbs
state is well defined. For the evolution under $H$ with this initial
datum, there are constants $C,c>0$ independent of $L$ such that
\begin{equation}\label{e:locbounds}
 c\leq\frac1V\av{\Num}_0\leq C,\qquad
 \sup_{t\in\R}\frac1V\av T_t\leq C.
\end{equation}
For both the initial momentum measures per unit volume and the
averages \eqref{e:nu}, every subsequential weak limit satisfies
\eqref{eq:limtail}, and the truncated moments satisfy \eqref{e:cut}.
If $W\geq0$, the conclusions hold without the restriction on $\epsilon_L$.
\end{prop}

We first prove \eqref{e:locbounds}, from which the assertions for
the time averages follow by \cref{t:large}. At time zero, the state
is stationary for $K^\loc\coloneqq\bigoplus_n K_n$, but need not be
stationary for $H$. For $A$ as in \eqref{e:tests}, we will show that
the spatial average of the expectation of $[A,H]$ tends to zero as
$L\to\infty$. Since we assume no regularity of the momentum and
particle-number multipliers, we work with the quadratic forms.

\subsubsection{Control of the number of close pairs}
Since $|W_1(x)|\leq W_1(0)$, we have
$W_0(x)\geq W(x)-W_1(0)$. The right-hand side is continuous and
strictly positive at zero. Hence, there exist $a>0$ and an even
continuous cutoff $0\leq\theta\leq1$ supported in $B_R$, equal to
one near zero, such that $W-a\theta\geq W_1$. For any $s_i\geq0$,
\begin{equation}
 \sum_{i,j}s_i s_j(W-a\theta)(x_i-x_j)
 \geq\sum_{i,j}s_i s_j W_1(x_i-x_j)\geq0 .
\end{equation}
Repeating the argument of \eqref{e:replicate} for $W-a\theta$,
with the weights $s_i$ and the diagonal terms included, we deduce that
$\sum_{i,j}s_i s_j(W_L-a\theta_L)(x_i-x_j)\geq0$. In particular,
we need not periodize $W_1$ separately.

Let $\beta_i=\beta(x_i)$, $\Theta=\sum_{i<j}\theta_L(x_i-x_j)$,
and $\mathcal{P}_R=\sum_{i<j}\id_{\dist(x_i,x_j)\leq R}$. Taking
$s_i=\sqrt{\beta_i}$ and subtracting the diagonal terms, we find
for a.e.\ configuration
\begin{align}
 \sum_{i<j}U_\beta(x_i,x_j)
 &=\sum_{i<j}\sqrt{\beta_i\beta_j}\,W_L(x_i-x_j)
   +\frac12\sum_{i<j}(\sqrt{\beta_i}-\sqrt{\beta_j})^2W_L(x_i-x_j)
       \notag\\
 &\geq a\beta_*\Theta-\frac{W(0)-a}{2}\sum_i\beta_i
        -\frac12\|W\|_\infty\epsilon_L^2\mathcal{P}_R. \label{e:repulsion}
\end{align}
To estimate $\mathcal{P}_R$, we partition the torus into cubes
with side lengths bounded above and below independently of $L$
and sufficiently small that $\theta_L(x-y)=1$ for $x,y$ in the
same cube. We denote by $n_Q$ the number of particles in $Q$ and
write $Q\sim Q'$ if $\dist(Q,Q')\leq R$, allowing $Q=Q'$. Since
each cube has at most $C_0$ neighbors, we have
\begin{align}
 \mathcal{P}_R&\leq\frac12\sum_Q\sum_{Q'\sim Q}n_Qn_{Q'}
 \leq\frac14\sum_Q\sum_{Q'\sim Q}(n_Q^2+n_{Q'}^2)\notag\\
 &\leq\frac{C_0}2\sum_Q n_Q^2
 =\frac{C_0}2\pa*{n+2\sum_Q\binom{n_Q}2}
 \leq\frac{C_0}2(n+2\Theta). \label{e:paircount}
\end{align}
Taking $C_0\|W\|_\infty\epsilon_*^2\leq a\beta_*$, we see that the
coefficient of $\Theta$ in the resulting lower bound is at least
$a\beta_*/2$ for $L$ sufficiently large. If $W\geq0$, we may use
$U_\beta\geq\beta_*W_L\geq\beta_*a'\theta_L$ a.e.\ for some $a'>0$,
shrinking the support of $\theta$ if necessary. Combining either
estimate with the one-body bound of \cref{s:forms}, we obtain
\begin{equation}\label{e:coerc}
 K^\loc\geq c_1T+c_2\Theta-C\Num,\qquad c_1,c_2>0,
\end{equation}
where we use the same notation for the direct sum of the pair
counts over all sectors.

By \eqref{e:ideal}, \eqref{e:coerc}, and the min--max principle,
$\Tr e^{-tK^\loc}<\infty$ for every $t>0$. As in the proof of
\cref{c:gibbs}, we deduce that the expectations of $\Num$, $|K^\loc|$,
$T$, and $\Theta$ are finite. Let $Z=\Tr e^{-K^\loc}$. Since the
multipliers are bounded and the supports separated, we have
$\la\Psi_S,K^\loc\Psi_S\ra\leq C|S|$ in the sense of forms for the
orthonormal family in \eqref{e:packets}. Thus, $\log Z\geq cV$ for
some $c>0$. Applying \eqref{e:entropy} with $D=-c_1 T/2+s\Num$
and using \eqref{e:coerc}, we find
\begin{align}
 cV\leq\log Z
 &\leq\frac{c_1}2\av T_0-s\av{\Num}_0+C'e^s V-\av{K^\loc}_0\notag\\
 &\leq-\frac{c_1}2\av T_0-c_2\av\Theta_0+(C-s)\av{\Num}_0+C'e^s V .
\end{align}
Choosing first $s>C+1$ for the upper bounds and then $s$ such that
$C'e^s<c/2$ for the lower bound, we deduce from \eqref{e:paircount} that
\begin{equation}
 c'V\leq\av{\Num}_0,\qquad \av{T+\mathcal{P}_R+\Num}_0\leq C''V .
\end{equation}
In particular, $\av H_0\leq\av{T+\|W\|_\infty \mathcal{P}_R}_0\leq C V$.
Hence, \eqref{e:locbounds} follows from \eqref{e:conserved}.

\subsubsection{Freezing the multipliers}
We now translate all four test functions in \eqref{e:tests} by
the \emph{same} $y$ and denote the resulting observable by $A_y$.
We write $\av{\cdot}_{0,\leq m}$ for the expectation in the initial
state restricted to $\Num\leq m$, without normalization. Since contraction
and insertion of smooth factors preserve $H^1$, so do $A_y$ and
$A_y^*$. Thus, if $K_n\Phi=E\Phi$ with $\|\Phi\|_2=1$ and
$\mathfrak k_n$ denotes the form of $K_n$, then
\begin{equation}
 \mathfrak k_n(A_y^*\Phi,\Phi)-\mathfrak k_n(\Phi,A_y\Phi)
 =E\pa*{\la A_y^*\Phi,\Phi\ra-\la\Phi,A_y\Phi\ra}=0 .
\end{equation}
Summing with the Gibbs weights, we conclude that $\av{[A_y,K^\loc]}_{0,\leq m}=0$
in the sense of forms. If we replace the multipliers by their
values at $y$, the generator becomes
$\beta(y)H-\xi(y)\cdot P_{\tot}-\zeta(y)\Num$. Since $[A_y,\Num]=0$
and $A_y=e^{-\ii y\cdot P_{\tot}}A e^{\ii y\cdot P_{\tot}}$, we have
$\nabla_y A_y=\ii[A_y,P_{\tot}]$. Hence, for a.e.\ $y$,
\begin{equation}\label{freeze}
 0=\av{[A_y,H]}_{0,\leq m}
   +\ii\frac{\xi(y)}{\beta(y)}\cdot\nabla_y\av{A_y}_{0,\leq m}+r_m(y),
\end{equation}
where
\begin{equation}
 r_m(y)\coloneqq\frac1{\beta(y)}
 \av{[A_y,K^\loc-\beta(y)H+\xi(y)\cdot P_{\tot}+\zeta(y)\Num]}_{0,\leq m}.
\end{equation}
We claim that
\begin{equation}\label{e:rgoal}
 \sup_m\frac1V\int_{\Lambda_L}|r_m(y)|\dd y=o_{L\to\infty}(1).
\end{equation}

We fix $D$ such that $B_D(0)$ contains the $R$-neighborhoods of
the supports of the four test functions. Let
$\lambda_0=(\zeta_0,\xi_0,\beta_0)$, $\lambda(x)=\lambda_0(x/L)$,
and $d_y^2=\int_{B_D(y)}|\lambda(x)-\lambda(y)|^2\dd x$.
By a change of variables and continuity of translations in $L^2$,
\begin{align}
 \frac1V\int_{\Lambda_L}d_y^2\dd y
 &=\int_{B_D(0)}\int_{\T^\d}|\lambda_0(X+z/L)-\lambda_0(X)|^2\dd X\dd z
 \xrightarrow[L\to\infty]{}0. \label{e:translation}
\end{align}
Indeed, for each fixed $z$, the integral in $X$ tends to zero and
is bounded by $4\|\lambda_0\|_2^2$, so that we may apply the
dominated convergence theorem.

Let $\Omega_m$ be the direct sum of the eigenvectors in the sectors
$j\leq m$, each multiplied by the square root of its Gibbs weight.
We denote by $\Psi_m(x)$ the vector obtained by replacing each
$j$-particle eigenfunction $\psi$ by $\sqrt j\,\psi(x,\cdot)$,
with the convention that the vacuum component is zero. Setting
$\rho_m(x)=\|\Psi_m(x)\|^2$ and $\tau_m(x)=\|\nabla\Psi_m(x)\|^2$,
we have
\begin{equation}\label{e:slices}
 \int_{\Lambda_L}(\rho_m+\tau_m)=\av{\Num+2T}_{0,\leq m}\leq CV .
\end{equation}

\emph{The one-body terms.}
By \eqref{e:contraction}, the terms acting on the remaining variables
cancel. We compute the contribution of the variable $x_1$. Let
$f=f_{1,y}$ and $\delta_y\beta(x)=\beta(x)-\beta(y)$, and similarly
for $\xi,\zeta$. By \eqref{e:form}, before dividing by $\beta(y)$,
we obtain the scalar product of $a(g_{2,y})a(g_{1,y})\Omega_m$ with
\begin{align}
 a(f_{2,y})\int_{\Lambda_L}\bigg(&
   \frac{\delta_y\beta}2\nabla\bar f\cdot\nabla\Psi_m
   -\frac{\delta_y\xi}2\cdot
       \big(\bar f P\Psi_m+\ol{Pf}\,\Psi_m\big)
   -\delta_y\zeta\,\bar f\Psi_m\bigg)\dd x .
\end{align}
Indeed, the product of the factor $\sqrt j$ in $\Psi_m$ and the
factor $\sqrt{j-1}$ from $a(f_{2,y})$ is the coefficient in
\eqref{e:contraction} on the $j$-particle sector. Observe that
we have not differentiated any multiplier. We treat the other
three variables by permuting the indices or taking adjoints.
Using \eqref{e:car}, the uniform $C^1$ bounds on the translated
test functions, and the Cauchy--Schwarz inequality first in $x$
and then in $y$, we bound the average of the absolute values of
the errors by
\begin{align}
 &\frac CV\int_{\Lambda_L}d_y
       \pa*{\int_{B_D(y)}(\rho_m+\tau_m)}^{1/2}\dd y\notag\\
 &\qquad\leq C\pa*{\frac1V\int d_y^2\dd y}^{1/2}
       \pa*{\frac{|B_D|}V\int(\rho_m+\tau_m)}^{1/2}=o(1),
\end{align}
uniformly in $m$, by \eqref{e:translation}--\eqref{e:slices}.

\emph{The two-body terms.}
Using the slices before averaging over translations, we apply
\eqref{e:zterm} and \eqref{e:xterm} with the potential replaced by
\begin{equation}
 U_\beta(x,z)-\beta(y)W_L(x-z)
 =\frac12\big(\beta(x)-\beta(y)+\beta(z)-\beta(y)\big)W_L(x-z).
\end{equation}
The product of $\beta(x)-\beta(y)$ and a translated test function
has $L^2$ norm at most $Cd_y$, whereas $\beta(z)-\beta(y)$ is
independent of $x$. The vector $\Psi_m(z)$ occurs twice in
\eqref{e:zterm} and once in \eqref{e:xterm}. Using \eqref{e:car} and
$\|\Psi_m(z)\|=\sqrt{\rho_m(z)}\leq1+\rho_m(z)$, we bound the
average of the absolute value of the error by
\begin{align}
 &\frac CV\int_{\Lambda_L}\int_{B_D(y)}
     \big(d_y+|\beta(z)-\beta(y)|\big)(1+\rho_m(z))\dd z\dd y\notag\\
 &\qquad=\frac CV\int_{\Lambda_L}h_L(z)(1+\rho_m(z))\dd z,
 \quad
 h_L(z)\coloneqq\int_{B_D(z)}\big(d_y+|\beta(z)-\beta(y)|\big)\dd y .
 \label{e:h}
\end{align}
By boundedness of the multipliers, $0\leq h_L\leq C$. Moreover, by
the Cauchy--Schwarz inequality and \eqref{e:translation},
\begin{equation}
 \bar h_L\coloneqq\frac1V\int h_L
 \leq(|B_D|+|B_D|^{1/2})\pa*{\frac1V\int d_y^2\dd y}^{1/2}=o(1).
\end{equation}
It remains to rule out concentration of $\rho_m$ where $h_L$ is large.

Let $\gamma_m$ denote the one-particle density matrix of the
subnormalized state. By \eqref{e:car}, $0\leq\gamma_m\leq1$.
For $M\geq1$, let $P_M$ be the one-particle Fourier projection onto
$|p|\leq M$ and set $Q_M=1-P_M$. Writing each orbital $u$ as
$P_Mu+Q_Mu$ and using $|u|^2\leq2|P_Mu|^2+2|Q_Mu|^2$, we find
\begin{align}
 \frac1V\int h_L\rho_m
 &=\frac1V\Tr(\sqrt{h_L}\gamma_m\sqrt{h_L})\notag\\
 &\leq\frac2V\Tr(\sqrt{h_L}P_M\gamma_m P_M\sqrt{h_L})
       +\frac{2\|h_L\|_\infty}V\Tr(Q_M\gamma_m Q_M)\notag\\
 &\leq\frac2V\int h_L(z)P_M(z,z)\dd z+
           \frac{4\|h_L\|_\infty}{VM^2}\av T_{0,\leq m}
 \leq C\pa*{M^\d\bar h_L+\frac1{M^2}}, \label{e:density}
\end{align}
where we have used $P_M(z,z)=V^{-1}\#\{p\in\Lambda_L^*:|p|\leq M\}
\leq CM^\d$ and
\begin{equation}
 \Tr(Q_M\gamma_m Q_M)
 \leq M^{-2}\Tr((-\Delta)\gamma_m)
 =\frac{2}{M^2}\av T_{0,\leq m}
 \leq\frac{2}{M^2}\av T_0\leq\frac{CV}{M^2}.
\end{equation}
If $0<\bar h_L\leq1$, we take $M=\bar h_L^{-1/(\d+2)}$ in
\eqref{e:density}. It follows that $V^{-1}\int h_L\rho_m\leq
C\bar h_L^{2/(\d+2)}=o(1)$ uniformly in $m$. If $\bar h_L=0$,
the integral vanishes. Together with \eqref{e:h} and the one-body
estimates, this proves \eqref{e:rgoal}.

\subsubsection{Conclusion of the proof of \texorpdfstring{\cref{weak}}{Proposition 6.2}}
Since $\xi/\beta$ is only bounded and measurable, we cannot integrate
by parts directly in the middle term of \eqref{freeze}. Differentiating
the four translated test functions and using \eqref{e:car}, we see that
$\sup_y(\|A_y\|+\|\nabla_y A_y\|)\leq C$ independently of $L$.
Thus, for any smooth vector field $u$ on $\T^\d$, adding and
subtracting $u(y/L)$ and integrating by parts, we find
\begin{align}
 \left|\frac1V\int_{\Lambda_L}
       \frac{\xi(y)}{\beta(y)}\cdot\nabla_y\av{A_y}_{0,\leq m}\dd y\right|
 &\leq C\norm{\xi_0/\beta_0-u}_{L^1(\T^\d)}
   +\left|\frac1{LV}\int_{\Lambda_L}(\Div u)(y/L)\av{A_y}_{0,\leq m}\dd y\right|
   \notag\\
 &\leq C\norm{\xi_0/\beta_0-u}_{L^1(\T^\d)}
     +\frac CL\|\Div u\|_{L^1(\T^\d)}. \label{e:drift}
\end{align}
We now average \eqref{freeze} in $y$. In the expectation of
$[A_y,H]$, we first let $m\to\infty$ at fixed $L$, as in
\cref{s:hier}, using the spatially averaged state. We then let
$L\to\infty$ along any subsequence defining a limit state $\omega$
as in \cref{s:compact}. By \eqref{e:rgoal} and \eqref{e:drift},
\begin{equation}
 |K_\omega+B_\omega+J_\omega|\leq C\|\xi_0/\beta_0-u\|_{L^1(\T^\d)}.
\end{equation}
Approximating $\xi_0/\beta_0$ in $L^1$ by smooth vector fields, we
conclude that $K_\omega+B_\omega+J_\omega=0$. The assertions at
time zero now follow from \cref{r:static}. This completes the
proof of \cref{weak}.\hfill$\square$

\emph{Discontinuous inverse temperature.}
If $\d\geq2$ and $W$ takes a negative value, the grand-canonical
partition function can be infinite even under \eqref{e:fields}.
To see that \eqref{e:decomp} allows such potentials, let $W_1=g*g$
for a nonzero real radial $g\in C_c^\infty(B_{R/2}(0))$ of integral
zero. Since $g$ is even, $W_1(x-y)=\la g(x-\cdot),g(y-\cdot)\ra$,
so that $W_1$ is positive definite. Moreover, $W_1(0)>0$ and
$\int W_1=0$, so $W_1$ takes negative values. If we add a
nonnegative smooth radial $W_0$ positive at zero and supported
sufficiently close to zero, $W$ still takes negative values.

By continuity and evenness, we may choose $z$ with $W(z)<0$ and
$z_j>0$ for some $j$. We adapt the trial function argument of Fisher
and Ruelle \cite[Theorem~III and the ensuing remarks]{FR}.
Let $Q_\pm$ be cubes centered at $\pm z/2$ of side length $s$
sufficiently small that $Q_\pm\subset B_{R/2}(0)\cap\{\pm x_j>0\}$
and $W_L(x-y)\leq-\kappa<0$ for $x\in Q_+$, $y\in Q_-$.
On the centered unit cube, we set $\xi_0=\zeta_0=0$ and take
$\beta_0$ equal to $1$ on $\{x_j<0\}$ and $q^2$ elsewhere, where
$q\geq2$ is an integer to be chosen.

For each integer $m\geq1$, we form the normalized Slater determinant
$\Psi$ of $qm$ orthonormal Dirichlet eigenfunctions in $Q_-$ and
$m$ in $Q_+$, extended by zero. For $k$ particles in either cube,
we may choose distinct sine modes with indices at most
$\lceil k^{1/\d}\rceil$ in each coordinate. Since $\d\geq2$, their
total kinetic energy is at most
$\frac{\d\pi^2}{2s^2}k\lceil k^{1/\d}\rceil^2\leq C_s k^2$.
Wherever $\Psi\neq0$, the two cubes contain exactly $qm$ and $m$
particles, respectively. Thus, for $n=(q+1)m$, we have in the sense
of forms
\begin{align*}
 \la\Psi,K_n\Psi\ra
 &\leq 2C_s q^2m^2+\|W\|_\infty
 \pa*{\binom{qm}2+q^2\binom m2}-\frac{\kappa}2(1+q^2)qm^2\\
 &\leq q^2m^2\pa*{2C_s+\|W\|_\infty-\frac{\kappa q}2}.
\end{align*}
We now fix $q$ such that $2C_s+\|W\|_\infty-\kappa q/2\leq-1$.
By the variational principle, $\Tr_n e^{-K_n}\geq e^{q^2m^2}$
for every $m\geq1$. Thus, the grand-canonical partition function
in \eqref{e:G} is infinite for every $L>2R$.

\begin{samepage}
\begin{remark}\label{r:inverse}
We give a sufficient condition on the conserved densities of
\cite{NY} for the multipliers in \cref{weak} to be continuous.
Suppose that the map
\begin{equation}
 \lambda\mapsto(\p_0\psi,\p_1\psi,\p_2\psi,\p_3\psi,-\p_4\psi)(\lambda)
\end{equation}
\nopagebreak[4]
is continuous and injective on an open subset of
$\{\lambda\in\R^5:\lambda^4>0\}$, and that the continuous profile of
conserved densities takes values in its image. Here,
$\psi(\lambda)=\lim_{L\to\infty}L^{-3}\log Z_L(\lambda)$, where
$Z_L$ is the homogeneous partition function of
\cite[(2.8)--(2.10)]{NY}. In the rest frame, we have
$\psi=\beta P$, with $P$ as in \eqref{e:euler}, by \cite[(10.1)]{NY}.

The derivatives above are ordinary partial derivatives. Indeed,
holding $\lambda^0,\ldots,\lambda^3$ fixed, we have
\begin{equation}
 Z_L=\Tr\exp\pa*{\lambda^0\Num+\sum_{j=1}^3\lambda^j P_{\tot,j}
                  -\lambda^4 H},\qquad
 -\p_4\pa*{\frac{\log Z_L}{L^3}}=\frac{\av H}{L^3},
\end{equation}
which explains the minus sign in the energy component.
By invariance of domain, the inverse map is continuous. Since
the macroscopic torus is compact, the resulting multipliers are
bounded, $\min\lambda^4>0$, and $\epsilon_L\to0$. Here, we assume
injectivity independently of uniqueness of the Gibbs state.
We make no assumption on this inverse map in \cref{c:NY}.
\end{remark}
\end{samepage}

\subsection{Taking the thermodynamic limit first}
We now take the limits in the order used in the entropy estimate
of \cite{NY}.

\begin{cor}\label{c:iterated}
Let $\mu_L$ be the initial momentum measure per unit volume of
\cref{weak} or a measure \eqref{e:nu} satisfying the assumptions of
\cref{t:large}. For $w(r)=e^{ar}$ or $w(r)=e^{cr^2}$, $a,c>0$,
\begin{equation}\label{e:iterated}
 \lim_{K\to\infty}\liminf_{L\to\infty}
       \int_{|p|\leq K}w(|p|)\dd\mu_L(p)=+\infty.
\end{equation}
In particular, under the assumptions of \cref{weak},
\eqref{e:introweak} cannot hold for every fixed $K>0$ with $c>0$
and $C<\infty$ \emph{both independent of $K$}.
\end{cor}

\begin{proof}
The inner limit inferior in \eqref{e:iterated} is nondecreasing in
$K$. If it were bounded by $C$, we could choose $L_j\uparrow\infty$
such that $\int_{|p|\leq j}w(|p|)\dd\mu_{L_j}(p)\leq C+1$.
This contradicts \eqref{e:cut} with $M_{L_j}=j$, in view of
\eqref{e:compare} in the Gaussian case. Under the assumptions of
\cref{weak}, \eqref{e:introweak} therefore fails already at $t=0$.
\end{proof}
\section{The free gas and the role of the momentum cutoff}\label{s:scope}

For the homogeneous grand-canonical free gas, the occupation numbers
are independent, with expectations
\begin{equation}
 N_p=\frac1{1+\exp(\beta(|p|^2/2-\alpha\cdot p-\mu))}.
\end{equation}
Completing the square, we find that for $0<c<\beta/2$,
$e^{c|p|^2}N_p\leq C e^{-(\beta/2-c)|p|^2/2}$. Summing as in
\eqref{e:ideal}, we deduce the Gaussian bound uniformly in $L\geq1$.
For nonconstant multipliers, even for the free gas, we will see
that the two limits need not commute.

\subsection{The free gas with nonconstant multipliers}
\begin{prop}\label{p:free}
Let $W=0$ and take as initial datum the grand-canonical local Gibbs
state with multipliers as in \eqref{e:fields}. Set
\begin{equation}
 k(X,p)\coloneqq\frac{\beta_0(X)}2|p|^2-\xi_0(X)\cdot p-\zeta_0(X).
\end{equation}
\begin{enumerate}[(i)]
\item For every fixed $K,c>0$ and all times,
\begin{equation}\label{e:freelim}
 \lim_{L\to\infty}\frac1{L^\d}\sum_{|p|\leq K}
       e^{c|p|^2}N_p(\Gamma_L(t))
 =\frac1{(2\pi)^\d}\int_{|p|\leq K}\int_{\T^\d}
       \frac{e^{c|p|^2}}{1+\exp(k(X,p))}\dd X\dd p .
\end{equation}
In particular, \eqref{e:introweak} holds for $0<c<\beta_*/2$.
\item At fixed $L$, suppose that $\M_a(\Gamma_L(t))<\infty$ for some $a>0$.
If any one of $\zeta_0,\xi_0,\beta_0$ is a.e.\ constant on a nonempty
open set, then that multiplier is a.e.\ constant on $\T^\d$. If the
multipliers are smooth, then all three are real analytic.
\end{enumerate}
\end{prop}

\begin{proof}
Since $[T,n_p]=0$, all the occupations are conserved. We may therefore
work at $t=0$.

\emph{(i) Convergence at fixed cutoff.}
Let $F(s)=(1+e^s)^{-1}$. In the eigenbasis of $K_1$, the Gibbs weight
factors over the occupations, and a mode with eigenvalue $\lambda$
is occupied with probability $e^{-\lambda}/(1+e^{-\lambda})$.
Consequently, the one-particle density matrix is $F(K_1)$. Given
$p_L\in\Lambda_L^*$ such that $p_L\to p$, we conjugate $K_1$ by
the unitary map
\begin{equation}
 U_{L,p_L}:L^2(\T^\d)\to L^2(\Lambda_L),\qquad
 U_{L,p_L}f(x)=L^{-\d/2}e^{\ii p_L\cdot x}f(x/L).
\end{equation}
Writing $A_L=U_{L,p_L}^* K_1 U_{L,p_L}$ and
$D_L=p_L-\ii L^{-1}\nabla_X$, we have
$P U_{L,p_L}=U_{L,p_L}D_L$. We fix $C$ sufficiently large that
$B=C-\zeta_0-|\xi_0|^2/(2\beta_0)\geq1$. Completing the square in
\eqref{e:form}, we may write the quadratic form of $A_L+C$ as
\begin{align}
 q_L[f]
 &=\frac12\int \beta_0|D_L f|^2-\Re\int\bar f \xi_0\cdot D_L f
                         +\int(C-\zeta_0)|f|^2\notag\\
 &=\frac12\|\sqrt{\beta_0}(D_L-\xi_0/\beta_0)f\|_2^2+\|\sqrt B f\|_2^2.
 \label{e:square}
\end{align}
We claim that $(A_L+C)^{-1}$ converges strongly to multiplication
by $(k(\cdot,p)+C)^{-1}$.

Indeed, fix $h\in L^2(\T^\d)$ and set $f_L=(A_L+C)^{-1}h$. Since
$\|f_L\|_2^2\leq q_L[f_L]=\la f_L,h\ra\leq\|f_L\|_2\|h\|_2$,
both $f_L$ and $D_L f_L$ are bounded in $L^2$ by \eqref{e:square}.
Passing to a subsequence, we may assume that $f_L\rightharpoonup f$
in $L^2$. For smooth $g$, $D_Lg\to pg$ strongly in $L^2$. Hence,
componentwise,
\begin{equation}
 \la g,D_L f_L\ra=\la D_Lg,f_L\ra\longrightarrow\la pg,f\ra.
\end{equation}
By density, $D_L f_L\rightharpoonup pf$ in $L^2$. Passing to the
limit in the polarized form of \eqref{e:square}, we find
\begin{align}
 \la g,h\ra
 &=\lim_{L\to\infty} q_L(g,f_L)\notag\\
 &=\frac12\la\sqrt{\beta_0}(p-\xi_0/\beta_0)g,\sqrt{\beta_0}(p-\xi_0/\beta_0)f\ra
       +\la\sqrt B g,\sqrt B f\ra
 =\la g,(k(\cdot,p)+C)f\ra .
\end{align}
Thus, $f=(k(\cdot,p)+C)^{-1}h$. Moreover,
\begin{equation}
 \lim_{L\to\infty}q_L[f_L]=\la f,h\ra
 =\frac12\|\sqrt{\beta_0}(p-\xi_0/\beta_0)f\|_2^2+\|\sqrt B f\|_2^2.
\end{equation}
By the weak convergence of $f_L$ and $D_Lf_L$,
\begin{equation*}
 \pa*{\sqrt{\beta_0/2}(D_L-\xi_0/\beta_0)f_L,\sqrt B f_L}
 \rightharpoonup
 \pa*{\sqrt{\beta_0/2}(p-\xi_0/\beta_0)f,\sqrt B f}.
\end{equation*}
By \eqref{e:square} and the preceding limit of $q_L[f_L]$, the
norm of the left-hand side converges to that of the right-hand
side. Hence, the convergence is strong. Since $B\geq1$, we conclude
that $f_L\to f$ strongly in $L^2$. By uniqueness of the limit, the
whole sequence converges.

The resolvents are positive contractions, and $z\mapsto F(z^{-1}-C)$
extends continuously to $[0,1]$ by zero at $z=0$. By uniform
polynomial approximation and the spectral theorem,
\begin{align}
 N_{p_L}(\Gamma_L(0))
 &=\la e_{p_L},F(K_1)e_{p_L}\ra
 =\la 1,F(A_L)1\ra
 \longrightarrow\int_{\T^\d}F(k(X,p))\dd X . \label{e:mode}
\end{align}
By dominated convergence, the last integral is continuous in $p$.
We claim that
\begin{equation}
 \sup_{p\in\Lambda_L^*,\,|p|\leq K}
 \left|N_p(\Gamma_L(0))-\int_{\T^\d}F(k(X,p))\dd X\right|
 \xrightarrow[L\to\infty]{}0.
\end{equation}
Otherwise, we could choose a convergent sequence of modes in the
ball along which the difference stays bounded away from zero,
in contradiction with \eqref{e:mode}. Since the boundary of the
ball has Lebesgue measure zero and $L^{-\d}=(2\pi)^{-\d}(2\pi/L)^\d$,
\eqref{e:freelim} follows by Riemann summation. Finally, if
$\delta=\beta_*/2-c>0$, then
\begin{equation}
 \frac{e^{c|p|^2}}{1+\exp(k(X,p))}
 \leq e^{-\delta|p|^2+\|\xi_0\|_\infty|p|+\|\zeta_0\|_\infty}
 \leq C_\delta e^{-\delta|p|^2/2}
\end{equation}
for a.e.\ $X$, with $C_\delta$ independent of $X$ and $K$.
Integrating in $X,p$, we deduce \eqref{e:introweak}.

\emph{(ii) Necessary conditions at fixed volume.}
By positivity of the one-particle Gibbs weights, \eqref{e:positivity},
and \cref{l:analytic}, all eigenfunctions of $K_1$ are real analytic.
Applying \cref{l:jets} and \eqref{e:adj} with $n=1$, we find a real
analytic function $D\not\equiv0$ such that
\begin{equation}\label{e:freeprod}
 D\beta,\qquad D\pa*{-\tfrac12\nabla\beta+\ii\xi},\qquad
 D\pa*{\tfrac{\ii}2\Div\xi-\zeta}
\end{equation}
are real analytic distributions. Multiplying the three expressions
by $\bar D$ and taking the real part of the first, the imaginary
part of the second, and the negative of the real part of the third,
we obtain real analytic representatives of $|D|^2\beta$, $|D|^2\xi$,
and $|D|^2\zeta$, respectively.
If a multiplier equals $a_0$ a.e.\ on an open set, the corresponding
product equals $a_0|D|^2$ there, hence everywhere. Since $D\neq0$
a.e., the multiplier equals $a_0$ a.e.\ on $\T^\d$.

For smooth multipliers, we claim that we may choose $D$ nonzero
at any prescribed point. Indeed, for $f$ smooth and any integer
$j\geq0$, solving for $\Delta f$ in \eqref{e:coeff} with $n=1$ and
using $\beta\geq\beta_*$, we obtain
\begin{align}
 \|f\|_{H^{j+2}}
 &\leq C_j(\|\Delta f\|_{H^j}+\|f\|_2)
 \leq C_j'(\|K_1 f\|_{H^j}+\|f\|_{H^{j+1}})\notag\\
 &\leq \tfrac12\|f\|_{H^{j+2}}+C_j''(\|K_1 f\|_{H^j}+\|f\|_2),
\end{align}
where we have used interpolation in the last line. Choosing $C$
such that $K_1+C\geq1$ and iterating, we find
\begin{equation}
 \|f\|_{C^2}\leq C_m\|f\|_{H^{2m}}
 \leq C_m'\|(K_1+C)^m f\|_2,\qquad 2m>2+\d/2,
\end{equation}
by Sobolev embedding. Since $f$ belongs to the domain of every
power of $K_1$, its eigenfunction expansion converges in the graph
norm on the right, hence in $C^2$. At any given point, the rows
$\mathcal J f$ for smooth $f$ span $\C^{\d+2}$, as we see by
multiplying the polynomials in the proof of \cref{l:jets} by a
smooth cutoff. Since the span of the rows of the eigenfunctions is
closed, it contains every such row. We may therefore choose $D$
nonzero at the given point and divide by $|D|^2$ in a neighborhood
of this point. This proves the analyticity of the three multipliers.
\end{proof}

\begin{ex}\label{ex:bump}
Let $\beta_0$ be constant, $\xi_0=0$, and $\zeta_0$ a nonzero smooth
function supported in a coordinate ball. For every $0<c<\beta_*/2$,
\begin{align}
 \lim_{K\to\infty}\lim_{L\to\infty}
 \frac1{L^\d}\sum_{|p|\leq K}e^{c|p|^2}N_p(\Gamma_L(0))&<\infty,
 \notag\\
 \lim_{L\to\infty}\lim_{K\to\infty}
 \frac1{L^\d}\sum_{|p|\leq K}e^{c|p|^2}N_p(\Gamma_L(0))&=+\infty .
\end{align}
Indeed, the first assertion follows from \cref{p:free}(i). Since
$\zeta_0$ vanishes on an open set but is not identically zero, it
follows from part~(ii) that every positive exponential moment is
infinite at fixed $L$. The second assertion now follows from
\eqref{e:compare}. For the interactions of
\cref{weak}, even with constant multipliers, the first expression
with $\liminf_{L\to\infty}$ in place of $\lim_{L\to\infty}$ is
infinite by \cref{c:iterated}.
\end{ex}

\subsection{The weight and the range of the potential}
Can we replace the exponential weight in \cref{t:main} by a
polynomial weight? Can we dispense with the assumption on the
range of the interaction?

\begin{remark}\label{r:poly}
Let $W\in C_c^\infty(\R^\d)$ and fix $L,n$. All polynomial moments
of the momentum distribution of the homogeneous canonical Gibbs
state at rest are finite. Indeed, let $\psi$ be a normalized
eigenfunction of $H_n$ with eigenvalue $E$. By
$-\frac12\Delta\psi=(E-V_n)\psi$ and elliptic regularity on the torus,
\begin{equation}
 \|\psi\|_{H^{s+2}}\leq C_{s,L,n,W}(1+|E|)\|\psi\|_{H^s},
 \qquad s=0,2,\ldots .
\end{equation}
Given $r>0$, we choose an integer $m$ such that $4m\geq r$.
Iterating and using \eqref{e:fourier} with weight $|p|^r$, we find
\begin{equation}
 \sum_p |p|^r\la\psi,n_p\psi\ra
 \leq n\|\psi\|_{H^{2m}}^2\leq C(1+|E|)^{2m}.
\end{equation}
Multiplying by $e^{-\beta E}$ and summing over an eigenbasis, we
obtain the assertion, since $H_n$ is bounded below and
$\Tr_n e^{-\beta H_n/2}<\infty$. The bound may depend on $L$.
\end{remark}

\Needspace*{3\baselineskip}
\begin{ex}\label{ex:cos}
In the proof of \cref{t:main}, we used that the potential vanishes
on an open set. On a circle of length $L$, consider instead the
potential $v\cos(k(x_1-x_2))$, where $k=2\pi/L$ and $v\neq0$.
We restrict the two-particle Hamiltonian to the invariant subspace
of odd functions of the relative coordinate. The total momentum
is zero, and the restriction has compact resolvent. The sine
coefficients of any eigenfunction of energy $E$ satisfy
\begin{equation}
 (k^2j^2-E)c_j=-\frac v2(c_{j-1}+c_{j+1}),\qquad
 j\geq1,\qquad c_0=0 .
\end{equation}
Setting $s_j=\sup_{l\geq j}|c_l|$, we have for $j$ sufficiently large
\begin{equation}
 s_j\leq\sup_{l\geq j}\frac{|v|s_{j-1}}{|k^2l^2-E|}
 \leq Cj^{-2}s_{j-1}.
\end{equation}
If $s_j=0$ for some $j$, then $c_j=c_{j+1}=0$. Since $v\neq0$,
the recurrence implies successively that all the preceding
coefficients vanish, a contradiction. Thus, $s_j>0$ for every $j$.
In particular, $s_{j+1}<s_j$ and $s_j=|c_j|$ for $j$ sufficiently large.
Solving the recurrence for $c_{j-1}$, we find the reverse bound
$s_{j-1}\leq C'j^2s_j$. Iterating the two inequalities, we find
that for some $A>1$ and all sufficiently large $j$,
\begin{equation}
 \frac{A^{-j}}{(j!)^2}\leq|c_j|\leq\frac{A^j}{(j!)^2}.
\end{equation}
Since the two momenta are $\pm jk$, every exponential moment is
finite and every positive Gaussian moment is infinite.
\end{ex}

\begin{ex}\label{ex:box}
We next give an example with $L<2R$. Fix $L>0$ and let
$W=\varphi*\id_{[-L/2,L/2]}$ on $\R$, where $\varphi$ is a
nonnegative even smooth function of integral one supported in
$[-\delta,\delta]$, $0<\delta<L/2$. We may take $R=L/2+\delta$.
As the translates of the interval tile the line up to endpoints,
$W_L\equiv1$. Hence, $H_n=T_n+\binom n2$. In the homogeneous
grand-canonical gas at rest, we condition on the occupations of
all modes other than $p$. If these modes contain a total of $m$
particles, the ratio of the conditional probabilities that mode
$p$ is occupied and that it is empty is
\begin{equation}
 \exp\pa*{-\beta\pa*{\frac{|p|^2}2-\mu+\binom{m+1}2-\binom m2}}
 =e^{-\beta(|p|^2/2-\mu+m)}.
\end{equation}
Thus, $N_p\leq e^{\beta\mu-\beta |p|^2/2}$, so that the Gaussian
bound holds at this $L$ for $0<c<\beta/2$.
\end{ex}

\subsection{The error in the current}\label{s:current}
We return to \eqref{e:loss} in \cite[Section~7.2, p.~43]{NY}.
We consider only the continuum, since lattice momenta lie in a
bounded set. Under the hypotheses of \cref{t:large}, fix a subsequence
along which $\nu_L\rightharpoonup\nu$. Since $\{|p|>M\}$ is open,
it follows from weak convergence along this subsequence and
\eqref{eq:limtail} that
\begin{equation}
 e^{bM}\liminf_{L\to\infty}\nu_L(\{|p|>M\})
 \geq e^{bM}\nu(\{|p|>M\})\xrightarrow[M\to\infty]{}+\infty
 \qquad(b>0).
\end{equation}
In particular, there are no $C,b>0$ and $M_j\to\infty$ such that
$\limsup_{L\to\infty}\nu_L(\{|p|>M_j\})\leq Ce^{-bM_j}$ for all $j$.
Observe that we have obtained no such lower bound for
$\nu_L(\{|p|>M_L\})$ along an arbitrary sequence $M_L\to\infty$.
The assertion \eqref{e:cut} concerns the moment \emph{inside} the cutoff.

The proof of \cite[Lemma~3.2, p.~21]{NY} involves a quadratic
weight and the kinetic part of the energy current a cubic weight.
The cutoff of \cite[p.~20]{NY} satisfies $|\widehat\phi_M(p)|\leq
e^{-M^2}$ for $|p|\geq2M$. Thus, for $j=2,3$ and any nonnegative
measure $\nu$,
\begin{align}
 \int |1-\widehat\phi_M(p)|\,|p|^j\dd\nu(p)
 &\geq(1-e^{-M^2})(2M)^j\nu(\{|p|>2M\}),\notag\\
 \int \left|1-|\widehat\phi_M(p)|^2\right|\,|p|^j\dd\nu(p)
 &\geq(1-e^{-2M^2})(2M)^j\nu(\{|p|>2M\}).
\end{align}
Applying \eqref{eq:limtail} at $2M$ with exponent $b/2$, we see that
neither integral is $O(e^{-bM})$ for $b>0$, even along a subsequence.
At fixed volume, the same holds at the times in \eqref{eq:raw}.

To see the possible cancellation in \cite[(3.7), p.~18]{NY}, we
first restrict $a_x=L^{-\d/2}\sum_p e^{\ii p\cdot x}a_p$ to finitely
many modes. By orthogonality,
\begin{align}
 \int_{\Lambda_L}\nabla a_x^*\Delta a_x\dd x
 &=\sum_p(-\ii p)(-|p|^2)n_p=\ii\sum_p p|p|^2 n_p,\notag\\
 -\frac{\ii}4\int_{\Lambda_L}
     \big(\nabla a_x^*\Delta a_x-\Delta a_x^*\nabla a_x\big)\dd x
 &=\frac12\sum_p p|p|^2 n_p .
\end{align}
Smearing both fields inserts the factor $|\widehat\phi_M(p)|^2$.
If the third absolute moment is finite, we may sum over all modes
by absolute convergence after taking expectations. The spatial
average of the expected error in the kinetic part of the energy current is
\begin{equation}
 \frac1{2L^\d}\sum_p(1-|\widehat\phi_M(p)|^2)p|p|^2 N_p ,
\end{equation}
which vanishes if $N_p=N_{-p}$ for all $p$ and the cutoff is real
and even. In \cite[(3.10)]{NY}, the current is tested against a
function of position. For smooth $g$ and finite Fourier sums,
\begin{align}
 &\int_{\Lambda_L} g(x)\av{\nabla a_x^*\Delta a_x}\dd x\notag\\
 &\qquad=\ii\sum_{p,q}p|q|^2
       \pa*{\frac1{L^\d}\int_{\Lambda_L}g(x)e^{\ii(q-p)\cdot x}\dd x}
       \av{a_p^*a_q}.
\end{align}
Thus, terms with $p\neq q$ may contribute for nonconstant $g$.
Our estimates on the occupations imply no strictly positive lower
bound for the magnitude of the error in the kinetic current.

It remains open whether one can derive the Euler equations for
the interacting gas by other estimates on the microscopic currents.
Does \eqref{eq:limtail} hold at a prescribed positive macroscopic
time without averaging in time?
\clearpage
\hypersetup{urlcolor=black}

\end{document}